\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={The critical point of the Born-rule measurement-induced transition on dynamical quantum trees},pdfauthor={Yan Ru Pei},pdfkeywords={measurement-induced phase transition, quantum trees, Born rule, random recursion, increasing concave order, Haar integrals}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Kk}{\mathcal K}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lmin}{\lambda_{\min}}
\newcommand{\law}{\operatorname{law}}
\newcommand{\icv}{\le_{\mathrm{icv}}}
\newcommand{\gicv}{\ge_{\mathrm{icv}}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The critical point of the Born-rule measurement-induced\\transition on dynamical quantum trees}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
Feng, Skinner and Nahum introduced dynamical quantum trees, on which a measurement-induced transition reduces to a random recursion for a single-qubit density matrix, and located the transition for Born-rule measurement outcomes from the linearised recursion. We prove that this transition occurs at their critical measurement strength. With \(x=2\ln\tan\theta\), the relevant first-moment coefficient is \(m(\theta)=\tfrac43\,x/\sinh x\), and the critical strength \(\theta_c\approx1.1001\) is the unique root of \(m=1\). For \(\theta\ge\theta_c\) the mean of the smaller eigenvalue \(Z_k\) of the root density matrix at depth \(k\) tends to zero, exponentially fast for \(\theta>\theta_c\) and at least as fast as \(1/(2+3k/8)\) at \(\theta_c\). For \(\theta<\theta_c\), \(Z_k\) converges in law to a limit with no atom at zero, and both the mean and the typical value \(\exp\E\ln Z_k\) have strictly positive limits. Near \(\theta_c\), for some constants \(C,C'\), the limiting mean lies between \(\exp(-C(\theta_c-\theta)^{-1/2}\ln^{1/2}(1/(\theta_c-\theta)))\) and \(C'(\theta_c-\theta)\). The proof rests on two structural facts. Under the Born rule, the expectation of a concave nondecreasing function of the output eigenvalue is concave in each input state, so the recursion is monotone for the increasing concave order and the entangling phase follows from a single sub-solution. A duality of the Haar averages, which underlies an identity of Feng, Skinner and Nahum for the linear coefficients, makes the logarithm of the linear coefficient a symmetric random walk under the size-biased measure.
\end{abstract}
\section{Introduction}

Unitary many-body dynamics interspersed with measurements can be in an entangling phase, in which entanglement survives the measurements, or a disentangling phase, in which the measurements purify the state. The two are separated by a measurement-induced phase transition \cite{srn,lcf,cnps}; see \cite{fknv} for a review. Exact results on such transitions are rare. Tree geometries are an exception. On a tree, the state reaching a node depends only on the subtree below it, so the dynamics reduces to a recursion for the law of a few-qubit density matrix. Nahum, Roy, Skinner and Ruhman used this structure for forced measurements and for random tree tensor networks, and related the resulting recursions to directed polymers on trees \cite{nrsr,ds88}.

Feng, Skinner and Nahum introduced dynamical quantum trees \cite{fsn}. In their collapse process, each node takes two qubits, weakly measures each of them in a Haar-random basis with strength \(\theta\in[\pi/4,\pi/2]\) (\(\theta=\pi/4\) is no measurement and \(\theta=\pi/2\) a projective one), applies a Haar-random two-qubit unitary, and measures one of the two qubits projectively; the other qubit is passed to the next level. Starting from maximally mixed leaves, the root of a depth-\(k\) tree carries a single-qubit density matrix whose smaller eigenvalue \(Z_k\in[0,1/2]\) measures how mixed it is. When all outcomes are sampled by the Born rule, the law of \(Z_k\) obeys a nonlinear random recursion. Feng, Skinner and Nahum linearised it, analysed the linearisation as a travelling wave in the manner of Derrida and Spohn \cite{ds88}, and located the transition at \(\theta_c\approx1.10010302468401\), the root of an explicit equation \cite[eqs.~(63)--(66)]{fsn}. In their analysis the travelling-wave exponent at the critical point is \(\lambda^*=1\), on the boundary between the glass class \(\lambda^*<1\) and the paramagnetic class \(\lambda^*>1\), which in general have different order-parameter scaling \cite[Secs.~IV.A--IV.B]{fsn}. They describe the scaling analysis near \(\theta_c\) as heuristic, ``leaving a more detailed and rigorous study of the recursion relations to the future'' \cite[Sec.~IV.B, p.~13]{fsn}.

The tree approach has since been extended to monitored trees with \(U(1)\) and \(SU(2)\) symmetry by Feng, Fishchenko, Gopalakrishnan and Ippoliti \cite{ffgi}, to Clifford circuits on expanding trees by Ferté and Cao \cite{fc}, to quantum inference problems on \(U(1)\)-symmetric trees by Kim, von Keyserlingk and Lamacraft \cite{kvkl}, and to noisy trees by Ravindranath, Han and Chen \cite{rhc}. Feng, Côté, Kourtis and Skinner observed the transition on tree circuits in a trapped-ion experiment \cite{fcks}. We are not aware of a rigorous treatment of the Born-rule recursion of \cite{fsn} itself.

\subsection{Main result}

We prove that the Born-rule collapse process of \cite{fsn} has its transition at the critical point found there. Put
\begin{equation}\label{eq:m-intro}
 m(\theta)=\frac43\,\frac{x}{\sinh x},\qquad x=2\ln\tan\theta,\qquad \theta\in[\pi/4,\pi/2),
\end{equation}
with \(m(\pi/4)=4/3\) and \(m(\pi/2)=0\). This is the first-moment coefficient \(\sum_s\sum_{i=1,2}\E[p(s)A_i(s,\theta)]\) of the linearised recursion \cite[eq.~(63)]{fsn}, in closed form (Theorem~\ref{thm:haar}); the equation \(m(\theta)=1\) is equivalent to \cite[eq.~(65)]{fsn}. The function \(m\) is strictly decreasing, so \(m(\theta)=1\) has a unique root \(\theta_c\).

\begin{theorem}[Critical point]\label{thm:main}
Let \(Z_k\) be the smaller eigenvalue of the root density matrix of the depth-\(k\) Born-rule collapse process of \cite{fsn} with measurement strength \(\theta\in[\pi/4,\pi/2]\), and let \(\theta_c\) be the unique root of \(m(\theta)=1\). Then \(Z_k\) converges in law to a random variable \(Z_\infty\), and:
\begin{enumerate}
\item[(i)] (disentangling phase) if \(\theta\ge\theta_c\), then \(\E Z_k\to0\) and \(\E\ln Z_k\to-\infty\). For \(\theta>\theta_c\), \(\E Z_k\le m(\theta)^k/2\); at \(\theta=\theta_c\), \(\E Z_k\le 1/(2+3k/8)\);
\item[(ii)] (entangling phase) if \(\theta<\theta_c\), then \(\PP(Z_\infty=0)=0\), \(\inf_k\E Z_k>0\), and \(\E\ln Z_k\) decreases to \(\E\ln Z_\infty>-\infty\).
\end{enumerate}
In particular, the mean \(\E Z_k\) and the typical value \(Z_k^{\mathrm{typ}}=\exp\E\ln Z_k\) both have strictly positive limits if and only if \(\theta<\theta_c\).
\end{theorem}

The last sentence confirms, for the Born-rule collapse process, the remark in \cite[Sec.~II.C]{fsn} that the mean and the typical value of \(Z_k\) have nonzero limits precisely in the entangling phase. Theorem~\ref{thm:main} collects Theorems~\ref{thm:disentangling} and~\ref{thm:entangling} below, which give explicit bounds: for \(\theta<\theta_c\) we exhibit \(a>0\) and \(n\ge1\), explicit in \(\theta\), with \(\E\min(Z_k,a)\ge a2^{-(n+1)}\) for every \(k\). Near the critical point (Theorem~\ref{thm:refined} and Corollary~\ref{cor:near}) we show
\[
 \exp\Bigl(-C(\theta_c-\theta)^{-1/2}\ln^{1/2}\tfrac{1}{\theta_c-\theta}\Bigr)\le\E Z_\infty\le C'(\theta_c-\theta)
\]
for \(\theta\) slightly below \(\theta_c\). These bounds concern the mean. Feng, Skinner and Nahum predict \(Z_\infty^{\mathrm{typ}}\sim\exp(-\kappa/\sqrt{\theta_c-\theta})\), with a constant \(\kappa>0\), for the typical value \cite[eq.~(67)]{fsn}, and for Born-rule measurements they expect the mean to scale like the typical value, up to a more slowly varying prefactor \cite[Sec.~IV.D, after eq.~(74), and Fig.~11]{fsn}. Our lower bound has the same functional form up to the square root of a logarithm in the exponent, but since \(\E Z_\infty\ge Z_\infty^{\mathrm{typ}}\) it is implied by \cite[eq.~(67)]{fsn} rather than a proof of it.

\subsection{Method}

The proof does not analyse the linearised recursion directly. It rests on two structural facts.

\emph{Born-rule concavity.} Under the Born rule, the outcome probability is the trace of the unnormalised post-measurement state. Hence the expectation of \(\varphi(Z')\) for the output eigenvalue \(Z'\) of a node is a Haar average of \(f(R)=\tr(R)\,\varphi(\lmin(R/\tr R))\), evaluated at the unnormalised output \(R\). For concave nondecreasing \(\varphi\), \(f\) is the perspective of a concave function, so it is concave and positively homogeneous. Since \(R\) depends linearly on each input state, the expectation is concave in each input (Lemma~\ref{lem:born-concavity}). Combined with the unitary invariance of the node, this makes the recursion monotone for the increasing concave order \cite[Chapter~4]{ss}: the laws of \(Z_k\) decrease in that order, converge, and dominate any law \(\nu\) with \(T^n\nu\) above \(\nu\) for some \(n\) (Theorem~\ref{thm:monotone}). The entangling phase then follows from a single sub-solution. A pathwise version of this monotonicity is false (Remark~\ref{rem:pathwise}).

\emph{Duality.} Let \(A_1\) be the linear coefficient of the recursion and \(p\) the Born probability of the outcome at pure inputs, as in \cite[eqs.~(52)--(53)]{fsn}. The function \(\chi(\lambda)=\E\sum_s p(s)A_1(s)^\lambda\) satisfies \(\chi(\lambda)=\chi(2-\lambda)\), also for complex \(\lambda\) (Theorem~\ref{thm:haar}(iii)). This is a rigorous form of the computation in \cite[App.~B]{fsn}, and its derivative at \(\lambda=1\) is the identity \(\sum_s\langle p(s)A_1(s)\ln A_1(s)\rangle=0\) of \cite[eq.~(62)]{fsn}. After size-biasing by \(A_1\), the logarithms of the coefficients along a branch of the tree form a symmetric random walk with bounded variance. A first-moment computation along one branch then produces a sub-solution whenever \(m>1\).

The disentangling side uses a Rayleigh quotient with one test vector and two exact Haar integrals, \(m\) and a second coefficient \(a_3=m-\tfrac38m^2\) (Theorem~\ref{thm:haar}(ii)), which give the quadratic bound \(\E[Z'\mid z_1,z_2]\le\frac m2(z_1+z_2)-\frac38m^2z_1z_2\). The Haar integrals follow from an elementary frame lemma (Lemma~\ref{lem:frame}); Feng, Skinner and Nahum computed \(m\) from the singular-value density of truncated Haar unitaries \cite[App.~C]{fsn}. The proof of Theorem~\ref{thm:main} uses no results from the theory of branching random walks, such as Biggins' martingale convergence theorem \cite{biggins} or estimates for killed branching random walks \cite{ghs}.

\subsection{Organisation}

Section~\ref{sec:results} defines the model, states all results and outlines their proofs. Sections~\ref{sec:monotone}--\ref{sec:haar} contain the proofs, Section~\ref{sec:open} discusses forced measurements and open problems, and Appendix~\ref{app:standard} collects standard facts.

\section{Model and results}\label{sec:results}

\subsection{The collapse process}\label{sec:model}

We follow \cite[Sec.~II.A]{fsn}. Write \(e_0=\ket0\) and \(e_1=\ket1\) for the standard basis of \(\C^2\) (spin up and down), and \(\sigma^x=\ket0\bra1+\ket1\bra0\). Fix \(\theta\in[\pi/4,\pi/2]\). For \(u\in U(2)\) and \(\sigma\in\{0,1\}\), the weak measurement with outcome \(\sigma\) in the basis \(u\) has the Kraus operator \cite[eq.~(1)]{fsn}
\begin{equation}\label{eq:kraus}
 K_\sigma(u)=\cos\theta\,\one+(\sin\theta-\cos\theta)\,u\ket\sigma\bra\sigma u^\dagger
 =\sin\theta\,u\ket\sigma\bra\sigma u^\dagger+\cos\theta\,u\ket{1-\sigma}\bra{1-\sigma}u^\dagger .
\end{equation}
The same \(u\) is used for both outcomes. Thus \(K_\sigma(u)\) is Hermitian, \(\cos^2\theta\,\one\le K_\sigma(u)^2\le\sin^2\theta\,\one\), \(\det K_\sigma(u)=\sin\theta\cos\theta\), and \(K_0(u)^2+K_1(u)^2=\one\).

\emph{Node.} Let \(G=U(4)\times U(2)\times U(2)\) carry its Haar probability measure, with elements \(g=(U,u_1,u_2)\). An outcome is a triple \(s=(\sigma_1,\sigma_2,\sigma_3)\in S=\{0,1\}^3\): the two weak-measurement outcomes and the outcome of the projective measurement. The node Kraus map for outcome \(s\) is
\begin{equation}\label{eq:node}
 M_s(g)=(\one\otimes\bra{\sigma_3})\,U\,\bigl(K_{\sigma_1}(u_1)\otimes K_{\sigma_2}(u_2)\bigr):\C^2\otimes\C^2\to\C^2,
 \qquad \sum_{s\in S}M_s(g)^\dagger M_s(g)=\one .
\end{equation}
This is the node tensor \(t(\sigma_1,\sigma_2,\sigma_2')\) of \cite[eqs.~(11)--(12)]{fsn}: weak measurements on both inputs, a Haar-random two-qubit unitary, and a projective \(S^z\) measurement of the second qubit, which is then discarded. Given input density matrices \(\rho_1,\rho_2\) on \(\C^2\), the node draws \(g\) from the Haar measure and then, given \(g\), draws \(s\) with the Born probability
\begin{equation}\label{eq:born}
 p_s=\tr R_s,\qquad R_s=M_s(g)(\rho_1\otimes\rho_2)M_s(g)^\dagger,
\end{equation}
and outputs \(\rho'=R_s/p_s\) \cite[eqs.~(9)--(10)]{fsn}.

\emph{Tree.} Let \(\rho^{(0)}=\frac12\one\), the maximally mixed leaf state \cite[Sec.~II.B, before eq.~(13)]{fsn}, and let \(\rho^{(k+1)}\) be the node output when the inputs are two independent copies of \(\rho^{(k)}\). This is the root state of the depth-\((k+1)\) collapse process \cite[Sec.~II.B and Fig.~3]{fsn}. Indeed, the two subtrees act on disjoint qubits with independent unitaries and a product initial state. Summing the Born probabilities of the top node over its outcomes gives \(1\), so the outcome records of the two subtrees keep their own Born laws and are independent of each other and of the unitaries of the top node. Set
\[
 Z_k=\lmin\bigl(\rho^{(k)}\bigr)\in[0,1/2],\qquad Z_k^{\mathrm{typ}}=\exp\E\ln Z_k,
\]
the smaller eigenvalue of the root state and its typical value \cite[eqs.~(16)--(17)]{fsn}.

If \(\theta=\pi/2\), each \(K_\sigma(u)\) has rank one, every node output is pure, and \(Z_k=0\) for \(k\ge1\). All statements below are trivial in that case, and \emph{we assume \(\theta\in[\pi/4,\pi/2)\) unless stated otherwise.}

\emph{Scalar recursion.} The conditional law of \(\lmin(\rho')\) given the inputs depends only on their eigenvalues and is symmetric in the two inputs (Lemma~\ref{lem:covariance}; this was observed in \cite[Sec.~IV.A]{fsn}). For \(z_1,z_2\in[0,1/2]\) put \(\rho_i=\operatorname{diag}(1-z_i,z_i)\), define \(R_s,p_s\) by \eqref{eq:born}, and for bounded measurable \(\varphi\) on \([0,1/2]\) let
\begin{equation}\label{eq:kernel}
 (K\varphi)(z_1,z_2)=\E\sum_{s\in S}p_s\,\varphi\bigl(\lmin(R_s)/p_s\bigr),
\end{equation}
where \(\E\) is the Haar expectation over \(g\). This is \(\E[\varphi(Z')\mid z_1,z_2]\) for the output eigenvalue \(Z'\). For probability laws \(\nu_1,\nu_2\) on \([0,1/2]\), let \(T(\nu_1,\nu_2)\) be the law of \(Z'\) when the input eigenvalues are independent with laws \(\nu_1,\nu_2\), and \(T\nu=T(\nu,\nu)\). Then \(\law(Z_k)=T^k\delta_{1/2}\).

\emph{Order.} For laws \(\nu,\nu'\) on \([0,1/2]\) write \(\nu\icv\nu'\) if \(\int\min(z,t)\,\nu(dz)\le\int\min(z,t)\,\nu'(dz)\) for every \(t\in[0,1/2]\). By Lemma~\ref{lem:icv}, this holds if and only if \(\int h\,d\nu\le\int h\,d\nu'\) for every continuous concave nondecreasing \(h\) on \([0,1/2]\); it is the increasing concave order \cite[Chapter~4]{ss} for laws on \([0,1/2]\). Every law \(\nu\) satisfies \(\delta_0\icv\nu\icv\delta_{1/2}\).

\subsection{Haar integrals and the critical point}

Fix \(g\) and \(s\). For \(a,b\in\{0,1\}\) let
\[
 v_{ab}=M_s(g)(e_a\otimes e_b)\in\C^2,\qquad n_{ab}=\|v_{ab}\|^2,\qquad d_{ab,cd}=\det[v_{ab},v_{cd}],
\]
the determinant of the \(2\times2\) matrix with columns \(v_{ab},v_{cd}\). At pure inputs \(\rho_1=\rho_2=\ket0\bra0\) the Born probability of \(s\) is \(n_{00}\). For small input eigenvalues the linearised recursion of \cite[eqs.~(51)--(53)]{fsn} reads \(Z'\simeq A_1(s)z_1+A_2(s)z_2\), with \(s\) drawn with probability \(p(s)\), where
\[
 p(s)=n_{00},\qquad A_1(s)=\frac{|d_{00,10}|^2}{n_{00}^2},\qquad A_2(s)=\frac{|d_{00,01}|^2}{n_{00}^2}.
\]
We use the Haar averages
\begin{equation}\label{eq:m-def}
\begin{gathered}
 m=\E\sum_s\frac{|d_{00,10}|^2+|d_{00,01}|^2}{n_{00}}=\sum_s\sum_{i=1,2}\E\bigl[p(s)A_i(s)\bigr],\\
 a_3=\E\sum_s\frac{|d_{00,11}|^2}{n_{00}},\qquad
 \chi(\lambda)=\E\sum_s n_{00}A_1^\lambda ,
\end{gathered}
\end{equation}
with \(\lambda\in\R\) and \(\chi(\lambda)\in(0,\infty]\). Thus \(m=m(\theta)\) is the left side of \cite[eq.~(63)]{fsn}. These quantities are well defined because \(n_{ab}>0\) almost surely (Section~\ref{sec:haar}).

\begin{theorem}[Haar integrals]\label{thm:haar}
Let \(\theta\in[\pi/4,\pi/2)\), \(\gamma=\tan\theta\) and \(x=2\ln\gamma\).
\begin{enumerate}
\item[(i)] \(\E\sum_s|d_{00,10}|^2/n_{00}=\E\sum_s|d_{00,01}|^2/n_{00}=m/2\), and
\[
 m(\theta)=\frac{16}{3}\,\frac{\ln\gamma}{\gamma^2-\gamma^{-2}}=\frac43\,\frac{x}{\sinh x}\qquad(m(\pi/4)=4/3).
\]
\item[(ii)] \(a_3=m-\frac38m^2\).
\item[(iii)] (Duality.) \(\chi(\lambda)=\chi(2-\lambda)\) for every real \(\lambda\); \(\chi(0)=\chi(2)=1\) and \(\chi(1)=m/2\); \(\chi\) is finite and log-convex on \([0,2]\), so \(\chi\le1\) there. For complex \(\lambda\) with \(\operatorname{Re}\lambda\in[0,2]\), \(\E\sum_sn_{00}A_1^\lambda\) converges absolutely and is invariant under \(\lambda\mapsto2-\lambda\).
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:haar-fsn}
Part (i) agrees with \cite[eq.~(C31)]{fsn}, \(X_{1,1}=\frac13\ln\gamma/(\gamma^2-\gamma^{-2})\) with \(m=16X_{1,1}\), and \(m=1\) is the critical-point equation \cite[eq.~(65)]{fsn}. Feng, Skinner and Nahum obtain these averages from the joint density of the singular values of a truncated Haar unitary \cite[App.~C]{fsn}; our proof uses the elementary frame lemma (Lemma~\ref{lem:frame}). Part (iii) is a rigorous form of the duality computation in \cite[App.~B]{fsn}. Since \(\chi\) is finite on \([0,2]\) and symmetric about \(1\), \(\chi'(1)=\E\sum_sn_{00}A_1\ln A_1=0\), which is the identity \cite[eq.~(62)]{fsn}.
\end{remark}

\begin{corollary}[Uniqueness of the critical strength]\label{cor:critical}
Set \(m(\pi/2)=0\). The function \(m\) is continuous and strictly decreasing on \([\pi/4,\pi/2]\), with \(m(\pi/4)=4/3\) and \(m'<0\) on \((\pi/4,\pi/2)\). Hence \(m(\theta)=1\) has a unique root \(\theta_c\in(\pi/4,\pi/2)\), equivalently the unique root of \(\ln\gamma/(\gamma^2-\gamma^{-2})=3/16\), \(\gamma=\tan\theta\) \cite[eq.~(65)]{fsn}. Its value is \(\theta_c\approx1.10010302468401\) \cite[eq.~(66)]{fsn}, and \(m'(\theta_c)<0\).
\end{corollary}

\begin{proof}
For \(x>0\), \(\frac{d}{dx}\frac{x}{\sinh x}=\frac{\sinh x-x\cosh x}{\sinh^2x}<0\) because \(\tanh x<x\), and \(x/\sinh x\) decreases from \(1\) at \(x=0\) to \(0\) as \(x\to\infty\). The map \(\theta\mapsto2\ln\tan\theta\) is a smooth increasing bijection from \([\pi/4,\pi/2)\) onto \([0,\infty)\) with derivative \(2/(\sin\theta\cos\theta)>0\). At \(\theta=\pi/2\), every \(K_\sigma(u)\) has rank one, so all \(v_{ab}\) are parallel, while \(n_{00}>0\) almost surely; thus \eqref{eq:m-def} gives \(m=0\), the limit of \(m(\theta)\) as \(\theta\to\pi/2\).
\end{proof}

\subsection{The transition}

\begin{theorem}[Disentangling side]\label{thm:disentangling}
Let \(\theta\in[\pi/4,\pi/2]\) and \(m=m(\theta)\). For all \(z_1,z_2\in[0,1/2]\) and \(k\ge0\),
\[
 \E[Z'\mid z_1,z_2]\le\frac m2(z_1+z_2)-\frac38m^2z_1z_2,\qquad \E Z_{k+1}\le m\,\E Z_k-\frac38m^2(\E Z_k)^2 .
\]
Consequently:
\begin{enumerate}
\item[(a)] \(\E Z_k\le m^k/2\);
\item[(b)] if \(m=1\), then \(\E Z_k\le1/(2+3k/8)\);
\item[(c)] if \(m>0\), then \(\lim_k\E Z_k\le\max\{0,\,8(m-1)/(3m^2)\}\).
\end{enumerate}
In particular, for \(\theta\ge\theta_c\), \(\E Z_k\to0\) and \(Z_k\to0\) in probability.
\end{theorem}

\begin{theorem}[Entangling side and limit law]\label{thm:entangling}
Let \(\theta\in[\pi/4,\pi/2)\) and \(m=m(\theta)\).
\begin{enumerate}
\item[(i)] Suppose \(m>1\). Put \(\varepsilon=\ln m\), \(\bar r=48/(m\cos^4\theta)\), \(\delta=\min\{1/2,\,\varepsilon/(4+64\bar r)\}\), \(n=\lceil(2\ln16)/\varepsilon\rceil\), \(L=4\delta n+(32n/m)^{1/2}\) and \(a=\delta e^{-L}\). Then for every \(k\ge0\),
\[
 \E\min(Z_k,a)\ge a\,2^{-(n+1)},\qquad \E Z_k\ge a\,2^{-(n+1)},\qquad \PP\bigl(Z_k\ge a\,2^{-(n+2)}\bigr)\ge2^{-(n+2)}.
\]
\item[(ii)] If \(m>1\), then \(\PP(Z_\infty=0)=0\), there is \(t>0\) with \(\sup_k\E[Z_k^{-t}]<\infty\), and \(\E\ln Z_k\) is nonincreasing in \(k\) and converges to \(\E\ln Z_\infty>-\infty\).
\item[(iii)] If \(m\le1\), then \(Z_\infty=0\) almost surely and \(\E\ln Z_k\to-\infty\).
\end{enumerate}
\end{theorem}

Here \(Z_\infty\) is the limit in law from Theorem~\ref{thm:monotone}(iv) below.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(\theta=\pi/2\) everything is trivial. Otherwise \(Z_k\) converges in law by Theorem~\ref{thm:monotone}(iv), and \(\theta\ge\theta_c\) if and only if \(m\le1\) by Corollary~\ref{cor:critical}. Part (i) is Theorem~\ref{thm:disentangling} with Theorem~\ref{thm:entangling}(iii). Part (ii) is Theorem~\ref{thm:entangling}(i)--(ii): \(\E Z_k\) is nonincreasing (Theorem~\ref{thm:monotone}(iii)) and bounded below by a positive constant.
\end{proof}

\subsection{Near the critical point}

\begin{theorem}[Refined lower bound on the mean]\label{thm:refined}
Let \(\theta\in[\pi/4,\pi/2)\) with \(m=m(\theta)>1\), and put \(\varepsilon=\ln m\), \(\bar r=48/(m\cos^4\theta)\) and \(\delta=\min\{1/2,\,\varepsilon/(4+8\bar r)\}\). Let \(n\) be an even positive integer with
\begin{equation}\label{eq:n-condition}
 e^{n\varepsilon/2}\ge 2e\Bigl(\frac{64\,(4(n/m)^{1/2}+1)}{9}\Bigr)^3,
\end{equation}
and put \(\Delta=4(n/m)^{1/2}\), \(a=\delta e^{-2\Delta}\) and \(q=e^{-2\Delta}/(2nm^n)\). Then for every \(k\ge0\),
\[
 \E\min(Z_k,a)\ge qa,\qquad \E Z_k\ge\frac{\delta e^{-4\Delta}}{2nm^n},\qquad \PP(Z_k\ge qa/2)\ge q/2 .
\]
Moreover there are \(C_1,C_2<\infty\) and \(\varepsilon_0>0\) such that if \(0<\varepsilon<\varepsilon_0\), then \eqref{eq:n-condition} holds for some even \(n\le(C_1/\varepsilon)\ln(1/\varepsilon)\), and \(\E Z_\infty\ge\exp\bigl(-C_2\varepsilon^{-1/2}\ln^{1/2}(1/\varepsilon)\bigr)\).
\end{theorem}

\begin{corollary}[Near-critical bounds on the mean]\label{cor:near}
There are \(\theta_0\in(\pi/4,\theta_c)\) and \(C,C'<\infty\) such that for \(\theta\in[\theta_0,\theta_c)\),
\[
 \exp\Bigl(-C(\theta_c-\theta)^{-1/2}\ln^{1/2}\frac{1}{\theta_c-\theta}\Bigr)\le\E Z_\infty\le\frac{8(m-1)}{3m^2}\le C'(\theta_c-\theta).
\]
Moreover there is \(c<\infty\) with \(\E Z_\infty\ge\exp(-c/(\theta_c-\theta))\) for all \(\theta\in[\pi/4,\theta_c)\).
\end{corollary}

\begin{remark}[Mean and typical value]\label{rem:mean-typical}
Theorem~\ref{thm:refined} and Corollary~\ref{cor:near} bound the mean \(\E Z_\infty\), and more precisely \(\E\min(Z_\infty,a)\). As explained after Theorem~\ref{thm:main}, the lower bound is implied by the prediction \cite[eq.~(67)]{fsn} for the typical value \(Z_\infty^{\mathrm{typ}}=\exp\E\ln Z_\infty\), by Jensen's inequality, and is not a proof of it. The upper bound is linear in \(\theta_c-\theta\) and far from the predicted form. Theorem~\ref{thm:entangling}(ii) shows that the typical value has a positive limit, without a rate.
\end{remark}

\subsection{The monotone structure}

The main tool is the following monotonicity of the recursion.

\begin{theorem}[Monotone structure]\label{thm:monotone}
Let \(\theta\in[\pi/4,\pi/2)\).
\begin{enumerate}
\item[(i)] If \(\varphi:[0,1/2]\to\R\) is concave and nondecreasing, then for each fixed \(z_2\) the function \(z_1\mapsto(K\varphi)(z_1,z_2)\) is concave and nondecreasing on \([0,1/2]\), and the same holds in \(z_2\). For every continuous \(\varphi\) on \([0,1/2]\), \(K\varphi\) is continuous.
\item[(ii)] If \(\nu_1\icv\nu_1'\) and \(\nu_2\icv\nu_2'\), then \(T(\nu_1,\nu_2)\icv T(\nu_1',\nu_2')\). In particular \(T\) and all its iterates \(T^n\) are monotone for \(\icv\).
\item[(iii)] \(\law(Z_{k+1})\icv\law(Z_k)\) for every \(k\). Hence \(\E h(Z_k)\) is nonincreasing in \(k\) for every continuous concave nondecreasing \(h\); in particular \(\E Z_k\) and \(\E\min(Z_k,t)\) are nonincreasing.
\item[(iv)] \(Z_k\) converges in law to a limit \(Z_\infty\) whose law \(\nu_\infty\) satisfies \(T\nu_\infty=\nu_\infty\), and \(\nu\icv\nu_\infty\) for every law \(\nu\) with \(T\nu=\nu\).
\item[(v)] (Sub-solution principle.) If a law \(\nu\) on \([0,1/2]\) satisfies \(T^n\nu\gicv\nu\) for some \(n\ge1\), then \(\law(Z_k)\gicv\nu\) for every \(k\ge0\).
\end{enumerate}
\end{theorem}

Part (v) reduces the entangling phase to exhibiting one law \(\nu\ne\delta_0\) that \(T^n\) pushes up in the increasing concave order. Theorems~\ref{thm:entangling}(i) and~\ref{thm:refined} construct two such laws. The proof of Theorem~\ref{thm:monotone} uses the node only through its covariance (Lemma~\ref{lem:covariance}), the Born rule (Lemma~\ref{lem:born-concavity}) and the almost-sure positivity of the \(n_{ab}\); we do not pursue other node ensembles here. The Born rule is used essentially: for forced measurements the proof of Lemma~\ref{lem:born-concavity} does not apply (Section~\ref{sec:open}).

\subsection{Structure of the proofs}

Theorem~\ref{thm:disentangling} (Section~\ref{sec:disentangling}) uses Theorem~\ref{thm:haar}(i)--(ii) and a Rayleigh quotient. Theorem~\ref{thm:entangling} (Section~\ref{sec:entangling}) uses Theorem~\ref{thm:monotone}(v) with a two-point law \(\nu=(1-q)\delta_0+q\delta_a\): if exactly one of the \(2^n\) leaves of a depth-\(n\) tree is mixed, the root eigenvalue follows a one-dimensional chain whose log-increments, after a change of measure, are symmetric by Theorem~\ref{thm:haar}(iii). Theorem~\ref{thm:refined} (Section~\ref{sec:near}) replaces the single mixed leaf by a mass distribution that is propagated one level at a time.

\section{The monotone structure}\label{sec:monotone}

Throughout this section \(\theta\in[\pi/4,\pi/2)\). We use that \(n_{ab}>0\) for all \(a,b\) and all \(s\), for almost every \(g\) (Lemma~\ref{lem:nondegenerate}).

\begin{lemma}[Covariance]\label{lem:covariance}
\begin{enumerate}
\item[(i)] For \(w_1,w_2\in U(2)\), \(M_s(g)(w_1\otimes w_2)=M_s(g\cdot w)\) with \(g\cdot w=(U(w_1\otimes w_2),\,w_1^\dagger u_1,\,w_2^\dagger u_2)\), and \(g\mapsto g\cdot w\) preserves the Haar measure.
\item[(ii)] Let \(F\) be the swap on \(\C^2\otimes\C^2\). Then \(M_{(\sigma_1,\sigma_2,\sigma_3)}(U,u_1,u_2)F=M_{(\sigma_2,\sigma_1,\sigma_3)}(UF,u_2,u_1)\), and \((g,s)\mapsto((UF,u_2,u_1),(\sigma_2,\sigma_1,\sigma_3))\) preserves Haar measure times counting measure.
\item[(iii)] Consequently, the conditional law of \(\lmin(\rho')\) given the inputs \(\rho_1,\rho_2\) depends only on their smaller eigenvalues and is symmetric in them. In particular \((K\varphi)(z_1,z_2)=(K\varphi)(z_2,z_1)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For \(w\in U(2)\), \(w^\dagger K_\sigma(u)w=K_\sigma(w^\dagger u)\) by \eqref{eq:kraus}, so \(K_\sigma(u)w=wK_\sigma(w^\dagger u)\). Haar measure on each factor is invariant under left and right multiplication. (ii) follows from \((A\otimes B)F=F(B\otimes A)\), since \(\one\otimes\bra{\sigma_3}\) does not involve the first two factors. (iii) Write \(\rho_i=w_iD_iw_i^\dagger\) with \(D_i=\operatorname{diag}(1-z_i,z_i)\). By (i), \(M_s(g)(\rho_1\otimes\rho_2)M_s(g)^\dagger=M_s(g\cdot w)(D_1\otimes D_2)M_s(g\cdot w)^\dagger\) for every \(s\), and \(g\cdot w\) has the Haar law; so the joint law of \((R_s)_{s\in S}\), and with it the law of the output, is the same as for the inputs \(D_1,D_2\). For the symmetry use (ii) and \(F(D_1\otimes D_2)F=D_2\otimes D_1\).
\end{proof}

The key input is the following concavity, which is where the Born rule enters.

\begin{lemma}[Born-rule concavity]\label{lem:born-concavity}
Let \(\varphi:[0,1/2]\to\R\) be concave and nondecreasing. For density matrices \(\rho_1,\rho_2\) on \(\C^2\) put
\[
 \Phi(\rho_1,\rho_2)=\E\sum_{s\in S}p_s\,\varphi\bigl(\lmin(R_s/p_s)\bigr),\qquad R_s=M_s(\rho_1\otimes\rho_2)M_s^\dagger,\quad p_s=\tr R_s .
\]
Then \(\rho_1\mapsto\Phi(\rho_1,\rho_2)\) is concave on the set of density matrices and invariant under \(\rho_1\mapsto w\rho_1w^\dagger\), \(w\in U(2)\). The same holds in \(\rho_2\).
\end{lemma}

\begin{proof}
On density matrices, \(\rho\mapsto\lmin(\rho)=\min_{\|y\|=1}\langle y,\rho y\rangle\) is concave with values in \([0,1/2]\), so \(G(\rho)=\varphi(\lmin(\rho))\) is concave. On the cone of positive semidefinite \(2\times2\) matrices let \(f(R)=\tr(R)\,G(R/\tr R)\) for \(R\ne0\) and \(f(0)=0\), the perspective of \(G\). It is positively homogeneous of degree one and superadditive: for \(R,R'\ne0\) and \(t=\tr R/\tr(R+R')\),
\[
 \frac{R+R'}{\tr(R+R')}=t\,\frac{R}{\tr R}+(1-t)\,\frac{R'}{\tr R'},
\]
so
\[
 f(R+R')\ge\tr(R+R')\Bigl[t\,G\Bigl(\frac{R}{\tr R}\Bigr)+(1-t)\,G\Bigl(\frac{R'}{\tr R'}\Bigr)\Bigr]=f(R)+f(R').
\]
A positively homogeneous superadditive function on a convex cone is concave. Now \(\Phi(\rho_1,\rho_2)=\E\sum_sf(M_s(\rho_1\otimes\rho_2)M_s^\dagger)\), and for fixed \((g,s,\rho_2)\) the map \(\rho_1\mapsto M_s(\rho_1\otimes\rho_2)M_s^\dagger\) is linear. Concavity is preserved under composition with linear maps, sums and averages. The invariance is Lemma~\ref{lem:covariance}(i).
\end{proof}

The Born weight \(p_s\) is exactly the normalisation of the post-measurement state, so the average of \(\varphi(Z')\) is a Haar average of a one-homogeneous concave functional of the \emph{unnormalised} output \(R_s\). Without the Born weight (forced measurements, Section~\ref{sec:open}) the functional \(R\mapsto G(R/\tr R)\) is homogeneous of degree zero and the argument does not apply.

\begin{proof}[Proof of Theorem~\ref{thm:monotone}]
(i) Fix \(z_2\), let \(\rho_2=\operatorname{diag}(1-z_2,z_2)\), and put \(k(y)=\Phi(\operatorname{diag}(1-y,y),\rho_2)\) for \(y\in[0,1]\). By Lemma~\ref{lem:born-concavity}, \(k\) is concave on \([0,1]\), and \(k(y)=k(1-y)\) by the invariance under conjugation with \(\sigma^x\). A concave function on \([0,1]\) that is symmetric about \(1/2\) is nondecreasing on \([0,1/2]\). On \([0,1/2]\), \(k(y)=(K\varphi)(y,z_2)\). The statement in \(z_2\) follows by Lemma~\ref{lem:covariance}(iii). For continuity: for almost every \(g\), all \(n_{ab}>0\), so \(p_s=\sum_{a,b}w_{ab}n_{ab}\ge\min_{a,b}n_{ab}>0\) for all \((z_1,z_2)\), where \(w_{ab}\) are the diagonal entries of \(\rho_1\otimes\rho_2\). Hence, for continuous \(\varphi\), \((z_1,z_2)\mapsto p_s\varphi(\lmin(R_s)/p_s)\) is continuous, and bounded by \(\sup|\varphi|\,p_s\) with \(\sum_sp_s=1\). Dominated convergence gives continuity of \(K\varphi\); this part does not use concavity.

(ii) Let \(t\in[0,1/2]\) and \(\varphi_t=\min(\cdot,t)\). By (i), \(K\varphi_t\) is continuous, and concave and nondecreasing in each variable. Applying Lemma~\ref{lem:icv} first in \(z_1\) and then in \(z_2\),
\[
 \int\varphi_t\,dT(\nu_1,\nu_2)=\iint K\varphi_t\,d\nu_1\,d\nu_2\le\iint K\varphi_t\,d\nu_1'\,d\nu_2\le\iint K\varphi_t\,d\nu_1'\,d\nu_2'=\int\varphi_t\,dT(\nu_1',\nu_2').
\]
In the second step, \(z_2\mapsto\int K\varphi_t(z_1,z_2)\,\nu_1'(dz_1)\) is again continuous, concave and nondecreasing.

(iii) \(\law(Z_1)\icv\delta_{1/2}=\law(Z_0)\). If \(\law(Z_k)\icv\law(Z_{k-1})\), apply \(T\) and (ii). The consequence follows from Lemma~\ref{lem:icv}.

(iv) For each \(t\), \(h_k(t)=\E\min(Z_k,t)\) is nonincreasing in \(k\) by (iii), so it converges to some \(h(t)\). The laws \(\nu_k=\law(Z_k)\) live on the compact interval \([0,1/2]\). Any two subsequential weak limits \(\nu,\nu'\) satisfy \(\int\min(z,t)\,\nu(dz)=h(t)=\int\min(z,t)\,\nu'(dz)\) for every \(t\), and \(t\mapsto\int\min(z,t)\,\nu(dz)=\int_0^t\nu((u,1/2])\,du\) determines \(\nu\). So \(\nu_k\to\nu_\infty\) weakly. For continuous \(\varphi\), \(K\varphi\) is continuous by (i), so \(\int\varphi\,dT\nu_k=\iint K\varphi\,d\nu_k\,d\nu_k\to\iint K\varphi\,d\nu_\infty\,d\nu_\infty=\int\varphi\,dT\nu_\infty\). Since \(T\nu_k=\nu_{k+1}\to\nu_\infty\), we get \(T\nu_\infty=\nu_\infty\). If \(\nu=T\nu\), then \(\nu=T^k\nu\icv T^k\delta_{1/2}=\nu_k\) by (ii), and letting \(k\to\infty\) in \(\int\min(z,t)\,\nu(dz)\le h_k(t)\) gives \(\nu\icv\nu_\infty\).

(v) By (ii), \(T^n\) is monotone, so \(T^{jn}\nu\gicv T^{(j-1)n}\nu\gicv\dots\gicv\nu\) for every \(j\), and \(\law(Z_{jn})=T^{jn}\delta_{1/2}\gicv T^{jn}\nu\gicv\nu\). For general \(k\), choose \(j\) with \(jn\ge k\) and use (iii): \(\law(Z_k)\gicv\law(Z_{jn})\gicv\nu\).
\end{proof}

\begin{remark}[No pathwise monotonicity]\label{rem:pathwise}
For fixed \((g,s)\) the output eigenvalue is not monotone in the input. With one input \(\operatorname{diag}(1-z,z)\) and the other pure, the output \(z'\) satisfies \(z'(1-z')=A_1\zeta/(1+\zeta r)^2\) with \(\zeta=z/(1-z)\) and \(r=n_{10}/n_{00}\) (Lemma~\ref{lem:one-arm}). The right side increases for \(\zeta<1/r\) and decreases for \(\zeta>1/r\), so it is not monotone in \(\zeta\in[0,1]\) when \(r>1\). Moreover, the Born law of \(s\) itself depends on the input. The increasing concave order is the natural replacement because of Lemma~\ref{lem:born-concavity}.
\end{remark}

\section{The disentangling side}\label{sec:disentangling}

For \(\theta=\pi/2\), \(m=0\) and \(Z'=0\), so there is nothing to prove; let \(\theta\in[\pi/4,\pi/2)\). For \(y\in\C^2\setminus\{0\}\) put \(y^\perp=(-\bar y_2,\bar y_1)/\|y\|\). Then \(\langle y^\perp,b\rangle=\det[y,b]/\|y\|\) for \(b\in\C^2\), so
\[
 |\langle v_{00}^\perp,v_{ab}\rangle|^2=\frac{|d_{00,ab}|^2}{n_{00}} .
\]
For inputs \(\rho_i=\operatorname{diag}(1-z_i,z_i)\) we have \(R_s=\sum_{a,b}w_{ab}v_{ab}v_{ab}^\dagger\) with
\[
 w_{00}=(1-z_1)(1-z_2),\quad w_{10}=z_1(1-z_2),\quad w_{01}=(1-z_1)z_2,\quad w_{11}=z_1z_2,
\]
and by the Cauchy--Binet formula
\begin{equation}\label{eq:cauchy-binet}
 \det R_s=\sum_{\{i,j\}}w_iw_j|d_{i,j}|^2,\qquad p_s=\tr R_s=\sum_iw_in_i,
\end{equation}
where \(i,j\) range over \(\{00,10,01,11\}\) and the first sum is over unordered pairs.

\begin{proof}[Proof of Theorem~\ref{thm:disentangling}]
Fix \((g,s)\). Testing the Rayleigh quotient of \(R_s\) with the unit vector \(v_{00}^\perp\), which is orthogonal to \(v_{00}\),
\[
 \lmin(R_s)\le\langle v_{00}^\perp,R_sv_{00}^\perp\rangle=\sum_{ab\ne00}w_{ab}|\langle v_{00}^\perp,v_{ab}\rangle|^2=\sum_{ab\ne00}w_{ab}\frac{|d_{00,ab}|^2}{n_{00}} .
\]
The Born weight cancels the normalisation: \(\E[Z'\mid z_1,z_2]=\E\sum_sp_s\,\lmin(R_s)/p_s=\E\sum_s\lmin(R_s)\). Hence, by Theorem~\ref{thm:haar}(i)--(ii),
\[
 \E[Z'\mid z_1,z_2]\le\frac m2(w_{10}+w_{01})+a_3w_{11}=\frac m2(z_1+z_2)-(m-a_3)z_1z_2=\frac m2(z_1+z_2)-\frac38m^2z_1z_2 .
\]
Write \(\bar z_k=\E Z_k\). Taking \(z_1,z_2\) to be independent copies of \(Z_k\) gives \(\bar z_{k+1}\le m\,\bar z_k-\frac38m^2\bar z_k^2\).

(a) \(\bar z_{k+1}\le m\,\bar z_k\) and \(\bar z_0=1/2\).
(b) If \(m=1\), then \(0<\bar z_{k+1}\le\bar z_k(1-\frac38\bar z_k)\); positivity holds because \(Z_k>0\) almost surely for \(\theta<\pi/2\), by \eqref{eq:cauchy-binet} and Lemma~\ref{lem:nondegenerate}. So \(1/\bar z_{k+1}\ge(1/\bar z_k)(1+\frac38\bar z_k)=1/\bar z_k+\frac38\), and \(1/\bar z_k\ge2+3k/8\).
(c) The limit \(\bar z_\infty=\lim_k\bar z_k\) exists by Theorem~\ref{thm:monotone}(iii) and satisfies \(\bar z_\infty\le m\,\bar z_\infty-\frac38m^2\bar z_\infty^2\). If \(\bar z_\infty>0\), this gives \(\bar z_\infty\le8(m-1)/(3m^2)\).

Finally, \(\PP(Z_k>\eta)\le\bar z_k/\eta\) for \(\eta>0\).
\end{proof}

\begin{remark}[Role of \(a_3\)]
For \(m<1\), the cruder bound \(a_3\le\E\sum_sn_{11}=1\) would already give \(\E Z_k\to0\). The exact value \(a_3=m-\frac38m^2\) gives the clean bound \(m^k/2\) and, through \(a_3<m\), the decay at \(\theta_c\) itself.
\end{remark}

\section{The entangling side and the limit law}\label{sec:entangling}

Throughout this section \(\theta\in[\pi/4,\pi/2)\). Write \(K_1\varphi(z)=(K\varphi)(z,0)=(K\varphi)(0,z)\) for the kernel with one mixed input and one pure input, and \(\varphi_a=\min(\cdot,a)\).

\subsection{A one-leaf sub-solution}

\begin{proposition}[One-leaf criterion]\label{prop:one-leaf}
Let \(a\in(0,1/2]\), \(n\ge1\) and \(N=2^n\), and suppose \(N\,(K_1^n\varphi_a)(a)\ge2a\). Then \(\nu=(1-q)\delta_0+q\delta_a\) with \(q=1/(2N)\) satisfies \(T^n\nu\gicv\nu\). Consequently \(\E\min(Z_k,t)\ge q\min(a,t)\) for all \(k\ge0\) and \(t\in[0,1/2]\).
\end{proposition}

\begin{proof}
For leaf values \(z=(z_\ell)\in[0,1/2]^N\) of a depth-\(n\) tree, let \((K^{(n)}\varphi)(z)\) be the expectation of \(\varphi\) at the root eigenvalue; by Lemma~\ref{lem:covariance}(iii) it is well defined. If all leaves of a subtree are \(0\), its root state is pure, since each node maps two pure inputs to a pure output. Hence, by induction on \(n\) and the symmetry \((K\varphi)(x,0)=(K\varphi)(0,x)\), if exactly one leaf equals \(a\) and all others are \(0\), then \((K^{(n)}\varphi)(z)=(K_1^n\varphi)(a)\).

Let \(\varphi\) be concave and nondecreasing on \([0,1/2]\) with \(\varphi(0)=0\), so \(\varphi\ge0\). With independent leaves of law \(\nu\), condition on the set of leaves equal to \(a\) and keep only the configurations with exactly one such leaf:
\[
 \int\varphi\,dT^n\nu\ge Nq(1-q)^{N-1}(K_1^n\varphi)(a).
\]
On \([0,1/2]\), \(\varphi(y)\ge(\varphi(a)/a)\min(y,a)\), by concavity and \(\varphi(0)=0\) for \(y\le a\) and by monotonicity for \(y\ge a\). Since \(K_1^n\) is a positive operator, \((K_1^n\varphi)(a)\ge(\varphi(a)/a)(K_1^n\varphi_a)(a)\ge2\varphi(a)/N\). With \((1-q)^{N-1}\ge1-(N-1)q\ge1/2\),
\[
 \int\varphi\,dT^n\nu\ge Nq\cdot\frac12\cdot\frac{2\varphi(a)}{N}=q\varphi(a)=\int\varphi\,d\nu .
\]
Applying this with \(\varphi=\varphi_t\), \(t\in[0,1/2]\), gives \(T^n\nu\gicv\nu\), and Theorem~\ref{thm:monotone}(v) gives the consequence.
\end{proof}

\subsection{The one-arm chain}

\begin{lemma}[One-arm node]\label{lem:one-arm}
Let the inputs be \(\rho_1=\operatorname{diag}(1-z,z)\) with \(z\in[0,1/2]\) and \(\rho_2=\ket0\bra0\), and put \(\zeta=z/(1-z)\) and \(r=n_{10}/n_{00}\). For almost every \(g\) and every \(s\),
\[
 R_s=(1-z)v_{00}v_{00}^\dagger+z\,v_{10}v_{10}^\dagger,\qquad p_s=(1-z)n_{00}+z\,n_{10},\qquad \det R_s=z(1-z)|d_{00,10}|^2,
\]
and the output \(z'=\lmin(R_s)/p_s\) satisfies
\begin{equation}\label{eq:one-arm}
 z'(1-z')=\frac{A_1\zeta}{(1+\zeta r)^2},
\end{equation}
so that \(z'=f(z,\omega)=\frac12\bigl(1-(1-4A_1\zeta/(1+\zeta r)^2)^{1/2}\bigr)\) is a function of \(z\) and \(\omega=(g,s)\). Let \(P_0\) be the probability measure on \(\Omega=G\times S\) with density \(n_{00}(g,s)\) with respect to Haar measure times counting measure; it is a probability measure because \(\sum_sn_{00}=1\). Then for every measurable \(\varphi\ge0\),
\[
 (K_1\varphi)(z)\ge(1-z)\,E_0[\varphi(f(z,\omega))],
\]
and for \(n\ge1\), with \(\omega_1,\dots,\omega_n\) independent with law \(P_0\), \(z_0=a\) and \(z_j=f(z_{j-1},\omega_j)\),
\begin{equation}\label{eq:chain}
 (K_1^n\varphi)(a)\ge E_0^{\otimes n}\Bigl[\prod_{j=1}^n(1-z_{j-1})\cdot\varphi(z_n)\Bigr].
\end{equation}
\end{lemma}

\begin{proof}
The formulas for \(R_s,p_s,\det R_s\) are \eqref{eq:cauchy-binet} with \(z_2=0\). The eigenvalues of \(R_s/p_s\) are \(z'\) and \(1-z'\), so \(z'(1-z')=\det R_s/p_s^2=z(1-z)|d_{00,10}|^2/((1-z)n_{00}+zn_{10})^2\); divide numerator and denominator by \((1-z)^2n_{00}^2\). Next, \((K_1\varphi)(z)=\E\sum_sp_s\varphi(f(z,(g,s)))\ge(1-z)\E\sum_sn_{00}\varphi(f(z,(g,s)))\), since \(p_s\ge(1-z)n_{00}\) and \(\varphi\ge0\). Then \eqref{eq:chain} follows by induction on \(n\), applying the one-step bound to \(K_1^{n-1}\varphi\ge0\).
\end{proof}

\begin{lemma}[Spine measure]\label{lem:spine}
Assume \(m>0\) and let \(Q\) be the probability measure on \(\Omega\) with \(dQ/dP_0=2A_1/m\); here \(E_0A_1=\chi(1)=m/2\). Put \(X=\ln A_1\). Then:
\begin{enumerate}
\item[(a)] \(E_Q[e^{uX}]=\chi(1+u)/\chi(1)\le2/m\) for \(u\in[-1,1]\), and \(E_Q[e^{iuX}]=E_Q[e^{-iuX}]\) for real \(u\); hence \(X\) and \(-X\) have the same law under \(Q\);
\item[(b)] \(E_QX=0\) and \(E_QX^2\le8/m\);
\item[(c)] \(E_Qr\le48/(m\cos^4\theta)=:\bar r\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \(E_Q[A_1^u]=(2/m)\E\sum_sn_{00}A_1^{1+u}=\chi(1+u)/\chi(1)\), and \(\chi\le1\) on \([0,2]\) by Theorem~\ref{thm:haar}(iii). The identity for imaginary exponents is the complex case of Theorem~\ref{thm:haar}(iii), with \(\lambda=1+iu\mapsto2-\lambda=1-iu\); equal characteristic functions give equal laws. (b) \(X\) is \(Q\)-integrable and symmetric, so \(E_QX=0\). Since \(2\cosh x\ge2+x^2\), \(x^2\le2(e^x+e^{-x})\), and \(E_QX^2\le2(\chi(2)+\chi(0))/\chi(1)=8/m\). (c) Using \(|d_{00,10}|^2\le n_{00}n_{10}\), \(n_{10}\le\|M_s\|^2\le1\) and Lemma~\ref{lem:aux}(i),
\[
 E_Qr=\frac2m\E\sum_s\frac{|d_{00,10}|^2n_{10}}{n_{00}^2}\le\frac2m\E\sum_s\frac{n_{10}^2}{n_{00}}\le\frac2m\sum_s\E\Bigl[\frac1{n_{00}(s)}\Bigr]\le\frac{48}{m\cos^4\theta}.\qedhere
\]
\end{proof}

Part (b) contains the identity \cite[eq.~(62)]{fsn}, \(\E\sum_sn_{00}A_1\ln A_1=(m/2)E_QX=0\). The change of measure to \(Q\) is the size-biasing along a distinguished branch, or spine, familiar from branching processes \cite{lpp}. Under \(Q\) the logarithms of the coefficients along a branch of the tree form a random walk with symmetric increments.

\begin{proposition}[One-arm chain estimate]\label{prop:chain}
Let \(m>1\) and let \(\varepsilon,\bar r,\delta,n,L,a\) be as in Theorem~\ref{thm:entangling}(i). Then \(2^n(K_1^n\varphi_a)(a)\ge2a\).
\end{proposition}

\begin{proof}
Put \(c=-\ln(1-\delta)\in(0,2\delta]\), using \(\delta\le1/2\). Let \(\omega_1,\dots,\omega_n\) be independent with law \(P_0\), with \(A^{(j)}=A_1(\omega_j)\), \(r_j=r(\omega_j)\), \(X_j=\ln A^{(j)}\), \(S_j=X_1+\dots+X_j\) and \(Y_j=\ln(1+2\delta r_j)\), and let \(z_j\) be the chain of \eqref{eq:chain}. Define the comparison sequence \(x_0=a\), \(x_j=x_{j-1}A^{(j)}/(1-\delta)^2=a\,e^{S_j+2cj}\), and the event \(G'=\{x_j\le\delta\text{ for all }0\le j\le n\}\).

\emph{Claim 1: on \(G'\), \(z_j\le x_j\), and hence \(z_j\le\delta\), for all \(j\le n\).} By induction, with \(z_0=x_0\). If \(z_{j-1}\le x_{j-1}\le\delta\), then by \eqref{eq:one-arm}
\[
 z_j(1-z_j)\le A^{(j)}\zeta_{j-1}=\frac{A^{(j)}z_{j-1}}{1-z_{j-1}}\le\frac{A^{(j)}x_{j-1}}{1-\delta}=(1-\delta)x_j\le\delta(1-\delta).
\]
Since \(y\mapsto y(1-y)\) is increasing on \([0,1/2]\) and \(z_j,\delta\in[0,1/2]\), \(z_j\le\delta\); then \(z_j=z_j(1-z_j)/(1-z_j)\le(1-\delta)x_j/(1-\delta)=x_j\).

\emph{Claim 2: on \(G'\), \(z_n\ge a\exp(S_n-2\sum_{j\le n}Y_j)\).} For \(z\le\delta\) we have \(z\le\zeta\le z/(1-\delta)\le2z\le2\delta\), so by \eqref{eq:one-arm}
\begin{equation}\label{eq:one-step-lower}
 z'\ge z'(1-z')=\frac{A_1\zeta}{(1+\zeta r)^2}\ge\frac{A_1z}{(1+2\delta r)^2}.
\end{equation}
Iterate, using Claim 1.

By \eqref{eq:chain}, the two claims, and \(\min(z_n,a)\ge a\min(e^{S_n-2\sum_jY_j},1)\) on \(G'\),
\[
 (K_1^n\varphi_a)(a)\ge(1-\delta)^n\,a\,E_0^{\otimes n}\Bigl[\min\bigl(e^{S_n-2\sum_jY_j},1\bigr);G'\Bigr].
\]
Change measure: \(dQ^{\otimes n}/dP_0^{\otimes n}=(2/m)^ne^{S_n}\), so \(2^nE_0^{\otimes n}[F]=m^nE_Q^{\otimes n}[e^{-S_n}F]\) and
\begin{equation}\label{eq:change}
 \frac{2^n(K_1^n\varphi_a)(a)}{a}\ge(1-\delta)^nm^n\,E_Q^{\otimes n}\Bigl[\min\bigl(e^{-2\sum_jY_j},e^{-S_n}\bigr);G'\Bigr].
\end{equation}
Under \(Q^{\otimes n}\) the \(X_j\) are independent and symmetric with \(E_QX_j^2\le8/m\) (Lemma~\ref{lem:spine}). Let \(\Delta=(32n/m)^{1/2}\) and \(\eta=E_QY_1\le2\delta E_Qr\le2\delta\bar r\), and consider
\[
 H=\{S_n\le0\}\cap\Bigl\{\max_{j\le n}|S_j|<\Delta\Bigr\}\cap\Bigl\{\sum_{j\le n}Y_j\le8n\eta\Bigr\}.
\]
By symmetry, \(Q(S_n>0)\le1/2\). By Kolmogorov's maximal inequality (Lemma~\ref{lem:kolmogorov}),
\[
 Q\Bigl(\max_{j\le n}|S_j|\ge\Delta\Bigr)\le\frac{nE_QX^2}{\Delta^2}\le\frac14 .
\] By Markov's inequality, \(Q(\sum_jY_j>8n\eta)\le1/8\). So \(Q^{\otimes n}(H)\ge1/8\). On \(H\), \(S_j+2cj<\Delta+2cn\le\Delta+4\delta n=L\), so \(x_j=ae^{S_j+2cj}\le ae^L=\delta\), that is, \(H\subset G'\); and \(e^{-S_n}\ge1\ge e^{-2\sum_jY_j}\ge e^{-16n\eta}\). Therefore \eqref{eq:change} gives
\[
 \frac{2^n(K_1^n\varphi_a)(a)}{a}\ge\frac18(1-\delta)^nm^ne^{-16n\eta}\ge\frac18\exp\bigl(n[\varepsilon-2\delta-32\delta\bar r]\bigr)\ge\frac18e^{n\varepsilon/2}\ge2,
\]
using \(1-\delta\ge e^{-2\delta}\), \(\delta(2+32\bar r)\le\varepsilon/2\) and \(n\ge(2\ln16)/\varepsilon\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entangling}(i)]
Propositions~\ref{prop:chain} and~\ref{prop:one-leaf} give \(\E\min(Z_k,t)\ge2^{-(n+1)}\min(a,t)\) for all \(k\) and \(t\). Take \(t=a\) and \(t=1/2\). Finally \(\E\min(Z_k,a)\le a2^{-(n+2)}+a\,\PP(Z_k\ge a2^{-(n+2)})\).
\end{proof}

\begin{remark}[What the argument uses]\label{rem:uses}
The proof of Theorem~\ref{thm:entangling}(i) uses: the Born rule, through Lemma~\ref{lem:born-concavity}; invariance of the node law under unitaries on each input (Lemma~\ref{lem:covariance} and Theorem~\ref{thm:haar}(iii)); \(m>1\); \(E_Q\ln A_1\le0\), the symmetry of \(\ln A_1\) under \(Q\) (for \(Q(S_n\le0)\ge1/2\)) and \(E_Q(\ln A_1)^2<\infty\) (for Kolmogorov's inequality), all three from the duality; and \(E_Qr<\infty\). For the linearised chain \(a e^{S_n}\), the bound \(\min(e^{S_n},1)\le e^{\lambda S_n}\) for \(\lambda\in[0,1]\) gives \(2^nE_0^{\otimes n}\min(e^{S_n},1)\le(\inf_{\lambda\in[0,1]}2\chi(\lambda))^n\). Since \(\chi\) is log-convex and symmetric about \(1\), the infimum is attained at \(\lambda=1\), where \(2\chi(1)=m\). This is why the first-moment equation \cite[eq.~(63)]{fsn} is the exact threshold. No second moment is needed, because the comparison law \(\nu\) has a single active leaf.
\end{remark}

\subsection{Limit law and typical value}

\begin{lemma}[Negative moments]\label{lem:negative-moment}
Let \(t\in(0,1)\) and \(z_1,z_2\in[0,1/2]\), not both \(0\). Then, with \(0^{-t}=\infty\),
\[
 \E[Z'^{-t}\mid z_1,z_2]\le8^t\,\E\sum_s\min\bigl(z_1^{-t}|d_{00,10}|^{-2t},\,z_2^{-t}|d_{00,01}|^{-2t}\bigr).
\]
\end{lemma}

\begin{proof}
\(\E[Z'^{-t}\mid z_1,z_2]=\E\sum_sp_s^{1+t}\lmin(R_s)^{-t}\). Since \(\lambda_{\max}(R_s)\le p_s\), \(\lmin(R_s)\ge\det R_s/p_s\), so \(p_s^{1+t}\lmin(R_s)^{-t}\le p_s^{1+2t}(\det R_s)^{-t}\le(\det R_s)^{-t}\), as \(p_s\le1\). By \eqref{eq:cauchy-binet}, \(\det R_s\ge w_{00}w_{10}|d_{00,10}|^2+w_{00}w_{01}|d_{00,01}|^2\), and \(w_{00}w_{10}=z_1(1-z_1)(1-z_2)^2\ge z_1/8\), \(w_{00}w_{01}\ge z_2/8\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entangling}(ii)]
\emph{No atom.} By \eqref{eq:cauchy-binet} and Lemma~\ref{lem:nondegenerate}, if \(z_1>0\) or \(z_2>0\) then \(\det R_s>0\) almost surely, so \(Z'>0\) almost surely; if \(z_1=z_2=0\) then \(Z'=0\). Hence \(\varpi:=\nu_\infty(\{0\})\) satisfies \(\varpi=\varpi^2\), because \(\nu_\infty=T\nu_\infty\). Also \(\varpi<1\), because \(\E Z_\infty=\lim_k\E Z_k>0\) by part (i). So \(\varpi=0\).

\emph{Negative moments.} Let \(M_k=\E[Z_k^{-t}]\). Take \(z_1,z_2\) to be independent copies of \(Z_k\) in Lemma~\ref{lem:negative-moment}, and bound the minimum by its second entry on \(\{z_2\ge c\}\) and by its first entry on \(\{z_2<c\}\). Since the node is independent of the inputs,
\begin{equation}\label{eq:negative-moment}
 M_{k+1}\le8^t\Lambda_t\bigl(c^{-t}+\PP(Z_k<c)\,M_k\bigr)\qquad\text{for every }c>0,
\end{equation}
with \(\Lambda_t\) from Lemma~\ref{lem:aux}(ii). As \(M_0=2^t\), all \(M_k\) are finite. Since \(\nu_\infty(\{0\})=0\), choose \(c>0\) with \(\nu_\infty([0,c])\le1/32\). By weak convergence and the portmanteau theorem, \(\limsup_k\PP(Z_k\le c)\le1/32\), so \(\PP(Z_k<c)\le1/16\) for \(k\ge k_0\). Choose \(t\in(0,1)\) with \(8^t\Lambda_t\le12\), possible because \(\Lambda_t\to8\) as \(t\downarrow0\). Then \(M_{k+1}\le12c^{-t}+\frac34M_k\) for \(k\ge k_0\), so \(\sup_kM_k\le\max\{\max_{k\le k_0}M_k,\,48c^{-t}\}<\infty\).

\emph{Typical value.} The function \(\varphi_J(z)=\ln(z+e^{-J})\) is continuous, concave and nondecreasing on \([0,1/2]\), so \(\E\varphi_J(Z_k)\) is nonincreasing in \(k\) by Theorem~\ref{thm:monotone}(iii). As \(J\to\infty\), \(\varphi_J\downarrow\ln\) pointwise with \(\varphi_J\le\ln(3/2)\), so \(\E\varphi_J(Z_k)\downarrow\E\ln Z_k\) by monotone convergence, and \(\E\ln Z_k\) is nonincreasing in \(k\). On \((0,1/2]\), \((\ln z)^2\le C_tz^{-t}\) for a constant \(C_t\), so \(\sup_k\E(\ln Z_k)^2<\infty\) and \((\ln Z_k)_k\) is uniformly integrable. Since \(Z_k\to Z_\infty\) in law, \(Z_\infty>0\) almost surely and \(\ln\) is continuous on \((0,1/2]\), we get \(\E\ln Z_k\to\E\ln Z_\infty\). The limit is finite because \(\E Z_\infty^{-t}\le\liminf_kM_k<\infty\), as \(z\mapsto z^{-t}\) is lower semicontinuous and nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entangling}(iii)]
By Theorem~\ref{thm:disentangling}, \(\E Z_k\to0\), so \(Z_\infty=0\). For \(\eta\in(0,1/2)\), \(\E\ln Z_k\le\PP(Z_k\le\eta)\ln\eta\to\ln\eta\), because \(\ln Z_k\le0\). Let \(\eta\downarrow0\).
\end{proof}

\section{A multi-scale sub-solution near the critical point}\label{sec:near}

The factor \(2^{-(n+1)}\) in Theorem~\ref{thm:entangling}(i) comes from allowing a single active leaf among \(2^n\). Monotonicity of \(T\) allows more: we iterate a one-step lower bound and, at every level, replace by exact zeros all mass that leaves a window \([b,\delta]\). Throughout, \(\theta\in[\pi/4,\pi/2)\), \(m>1\), and \(\varepsilon,\bar r,\delta\) are as in Theorem~\ref{thm:refined}; we use the notation \(P_0,Q,A_1,r\) of Section~\ref{sec:entangling}.

For a sub-probability measure \(\vartheta\) on \([b,\delta]\), where \(0<b\le\delta\le1/2\), write \(|\vartheta|\) for its mass and \(\nu_\vartheta=\vartheta+(1-|\vartheta|)\delta_0\), and define the killed, weighted kernel
\[
 (\Kk\vartheta)(B)=\int\vartheta(da)\,E_0\bigl[(1+2\delta r)^{-2};\,aA_1\in B\cap[b,\delta]\bigr]
\]
for Borel sets \(B\). Then \(\Kk\vartheta\) is a sub-probability measure on \([b,\delta]\) with \(|\Kk\vartheta|\le|\vartheta|\).

\begin{lemma}[One-step lower bound]\label{lem:one-step}
\(T\nu_\vartheta\gicv\nu_{\vartheta'}\) with \(\vartheta'=2(1-|\vartheta|)(1-\delta)\,\Kk\vartheta\), and \(|\vartheta'|\le2(1-|\vartheta|)|\vartheta|\le1/2\).
\end{lemma}

\begin{proof}
Let \(\varphi\) be concave and nondecreasing on \([0,1/2]\) with \(\varphi(0)=0\), so \(\varphi\ge0\) and \((K\varphi)(0,0)=0\). Expanding the product measure and dropping the nonnegative term with two active inputs,
\[
 \int\varphi\,dT\nu_\vartheta=\iint K\varphi\,d\nu_\vartheta\,d\nu_\vartheta\ge2(1-|\vartheta|)\int\vartheta(da)\,(K_1\varphi)(a).
\]
For \(a\le\delta\), Lemma~\ref{lem:one-arm} and \eqref{eq:one-step-lower} give
\((K_1\varphi)(a)\ge(1-a)E_0\varphi(f(a,\omega))\ge(1-\delta)E_0[\varphi(aA_1/(1+2\delta r)^2);\,b\le aA_1\le\delta]\). On that event \(aA_1\le1/2\), and concavity with \(\varphi(0)=0\) gives \(\varphi(cy)\ge c\varphi(y)\) for \(c\in[0,1]\). So \((K_1\varphi)(a)\ge(1-\delta)E_0[(1+2\delta r)^{-2}\varphi(aA_1);\,b\le aA_1\le\delta]\), that is, \(\int\varphi\,dT\nu_\vartheta\ge\int\varphi\,d\vartheta'=\int\varphi\,d\nu_{\vartheta'}\). Apply this to \(\varphi=\min(\cdot,t)\), \(t\in[0,1/2]\). The mass bound follows from \(|\Kk\vartheta|\le|\vartheta|\).
\end{proof}

\begin{lemma}[A symmetric walk returning inside a window]\label{lem:window}
Let \(X_1,\dots,X_n\) be independent and identically distributed, symmetric, with \(\E X_1^2\le\sigma^2\); let \(n=2h\), \(S_j=X_1+\dots+X_j\), and \(\Delta\ge2\sigma h^{1/2}\). Then
\[
 \PP\Bigl(\max_{j\le n}|S_j|\le2\Delta,\ 0\le S_n<1\Bigr)\ge\frac{9/32}{2\Delta+2}.
\]
\end{lemma}

\begin{proof}
Let \(S_j'=S_j\) and \(S_j''=S_{h+j}-S_h\) for \(j\le h\). The two halves are independent and, by symmetry, \((-S_j'')_{j\le h}\) has the law of \((S_j')_{j\le h}\). For each integer \(i\) with \([i,i+1)\cap[-\Delta,\Delta]\ne\emptyset\), of which there are at most \(2\Delta+2\), let \(p_i=\PP(S_h'\in[i,i+1),\ \max_{j\le h}|S_j'|\le\Delta)\). By Kolmogorov's maximal inequality (Lemma~\ref{lem:kolmogorov}), \(\sum_ip_i\ge1-h\sigma^2/\Delta^2\ge3/4\). On the event \(\{S_h'\in[i,i+1),\ -S_h''\in[i,i+1),\ \max_j|S_j'|\le\Delta,\ \max_j|S_j''|\le\Delta\}\) we have \(|S_n|<1\) and \(\max_{j\le n}|S_j|\le2\Delta\). Hence, by the Cauchy--Schwarz inequality,
\[
 \PP\Bigl(\max_j|S_j|\le2\Delta,\ |S_n|<1\Bigr)\ge\sum_ip_i^2\ge\frac{(\sum_ip_i)^2}{2\Delta+2}\ge\frac{9/16}{2\Delta+2}.
\]
The event \(\{\max_j|S_j|\le2\Delta\}\) is invariant under \(S\mapsto-S\), so its intersections with \(\{0\le S_n<1\}\) and with \(\{-1<S_n\le0\}\) have equal probability and together cover the event above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refined}]
Put \(b=\delta e^{-4\Delta}\), so that \(a/b=\delta/a=e^{2\Delta}\); let \(\vartheta_0=q\delta_a\) and \(\vartheta_{j+1}=2(1-|\vartheta_j|)(1-\delta)\Kk\vartheta_j\). With \(\omega_j,X_j,S_j,r_j\) as in the proof of Proposition~\ref{prop:chain}, write \(w_j=(1+2\delta r_j)^{-2}\) and \(W=\prod_{j\le n}w_j\).

\emph{Step 1.} \(T^j\nu_{\vartheta_0}\gicv\nu_{\vartheta_j}\) for all \(j\), by induction with Lemma~\ref{lem:one-step} and Theorem~\ref{thm:monotone}(ii): \(T^{j+1}\nu_{\vartheta_0}\gicv T\nu_{\vartheta_j}\gicv\nu_{\vartheta_{j+1}}\).

\emph{Step 2 (the masses stay small).} \(\Kk\) is a positive linear operator, the scalar factors are at most \(2\), and \(w_j\le1\). So for \(j\le n\), changing measure as in \eqref{eq:change},
\[
 |\vartheta_j|\le q\,2^jP_0^{\otimes j}\bigl(b\le ae^{S_i}\le\delta\ \text{for all }i\le j\bigr)=q\,m^jE_Q^{\otimes j}\bigl[e^{-S_j};\,b\le ae^{S_i}\le\delta,\ i\le j\bigr]\le q\,m^n\frac ab=\frac1{2n},
\]
since \(e^{-S_j}\le a/b\) on the event. Hence \(\prod_{j<n}(1-|\vartheta_j|)\ge1-n/(2n)=1/2\).

\emph{Step 3 (mass returned above \(a\)).} By Step 2 and linearity, \(\vartheta_n\ge\frac12(2(1-\delta))^n\Kk^n\vartheta_0\) as measures. Let
\[
 E'=\Bigl\{\max_{j\le n}|S_j|\le2\Delta,\ 0\le S_n<1\Bigr\}\subset\bigl\{b\le ae^{S_j}\le\delta\ \text{for all }j\le n,\ ae^{S_n}\ge a\bigr\}.
\]
Then
\begin{align*}
 \vartheta_n([a,\delta])&\ge\frac q2(2(1-\delta))^nE_0^{\otimes n}[W;E']=\frac q2(1-\delta)^nm^nE_Q^{\otimes n}[e^{-S_n}W;E']\\
 &\ge\frac q2(1-\delta)^nm^ne^{-1}E_Q^{\otimes n}[W;E'].
\end{align*}
By Hölder's inequality with exponents \(3\) and \(3/2\),
\[
 Q(E')=E_Q\bigl[W^{1/3}W^{-1/3}\one_{E'}\bigr]\le\bigl(E_Q[W;E']\bigr)^{1/3}\bigl(E_Q[W^{-1/2}]\bigr)^{2/3},
\]
and \(E_Q[W^{-1/2}]=(1+2\delta E_Qr)^n\le e^{2\delta\bar rn}\) by Lemma~\ref{lem:spine}(c). So \(E_Q[W;E']\ge Q(E')^3e^{-4\delta\bar rn}\). Under \(Q\) the steps are symmetric with \(E_QX^2\le8/m\) (Lemma~\ref{lem:spine}), and \(\Delta=4(n/m)^{1/2}=2(8/m)^{1/2}(n/2)^{1/2}\), so Lemma~\ref{lem:window} gives \(Q(E')\ge9/(64(\Delta+1))\). Since \((1-\delta)^ne^{-4\delta\bar rn}m^n\ge\exp(n[\varepsilon-\delta(2+4\bar r)])\ge e^{n\varepsilon/2}\), condition \eqref{eq:n-condition} gives
\[
 \vartheta_n([a,\delta])\ge\frac q2e^{-1}e^{n\varepsilon/2}\Bigl(\frac9{64(\Delta+1)}\Bigr)^3\ge q .
\]

\emph{Step 4.} For \(t\in[0,1/2]\),
\[
 \int\min(z,t)\,\nu_{\vartheta_n}(dz)\ge\min(a,t)\,\vartheta_n([a,\delta])\ge q\min(a,t)=\int\min(z,t)\,\nu_{\vartheta_0}(dz).
\]
With Step 1, \(T^n\nu_{\vartheta_0}\gicv\nu_{\vartheta_0}\), and Theorem~\ref{thm:monotone}(v) gives \(\E\min(Z_k,t)\ge q\min(a,t)\) for all \(k\). Taking \(t=a\) and \(t=1/2\) gives the first two bounds, as \(qa=\delta e^{-4\Delta}/(2nm^n)\); the probability bound follows from \(\E\min(Z_k,a)\le qa/2+a\,\PP(Z_k\ge qa/2)\).

\emph{Asymptotics.} As \(\varepsilon\downarrow0\) we have \(\theta\uparrow\theta_c\), so \(\bar r\le48/\cos^4\theta_c\) and \(\delta\ge c_0\varepsilon\) for a constant \(c_0>0\) once \(\varepsilon\) is small. The right side of \eqref{eq:n-condition} is at most \(C_3n^{3/2}\) for \(n\ge1\). An even \(n\) in \([N,N+2)\) with \(N=(4/\varepsilon)\ln(1/\varepsilon)\) has \(e^{n\varepsilon/2}\ge\varepsilon^{-2}\ge C_3n^{3/2}\) for small \(\varepsilon\), so \eqref{eq:n-condition} holds. Then \(m^n=e^{\varepsilon n}\le e^{2}\varepsilon^{-4}\), \(\Delta\le4n^{1/2}\), and
\[
 -\ln(qa)=4\Delta+\ln(1/\delta)+\ln(2n)+\varepsilon n=O\bigl(\varepsilon^{-1/2}\ln^{1/2}(1/\varepsilon)\bigr).
\]
Since \(\E Z_\infty=\lim_k\E Z_k\ge qa\), the last claim follows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:near}]
By Corollary~\ref{cor:critical}, \(\ln m\) is smooth, positive on \([\pi/4,\theta_c)\), and has derivative \(m'(\theta_c)<0\) at \(\theta_c\). Hence \(\varepsilon=\ln m(\theta)\) satisfies \(c_1(\theta_c-\theta)\le\varepsilon\le c_2(\theta_c-\theta)\) on \([\pi/4,\theta_c)\) for constants \(0<c_1\le c_2\). The upper bound is Theorem~\ref{thm:disentangling}(c), with \(m-1\le\sup|m'|\,(\theta_c-\theta)\) and \(m\ge1\). The lower bound on \([\theta_0,\theta_c)\) is Theorem~\ref{thm:refined}: choose \(\theta_0\) so that \(c_2(\theta_c-\theta_0)<\min\{\varepsilon_0,1\}\) and \(\theta_c-\theta_0<1/e\); then \(\varepsilon^{-1/2}\le c_1^{-1/2}(\theta_c-\theta)^{-1/2}\) and \(\ln(1/\varepsilon)\le\ln(1/c_1)+\ln(1/(\theta_c-\theta))\le C_5\ln(1/(\theta_c-\theta))\).

For the bound on all of \([\pi/4,\theta_c)\), use Theorem~\ref{thm:entangling}(i). There \(\varepsilon\le\ln(4/3)\), \(m\ge1\) and \(\bar r\le48/\cos^4\theta_c\), so \(\delta=\varepsilon/(4+64\bar r)\ge c_3\varepsilon\) and \(\delta\le\varepsilon/4\). Also \(n\le2\ln16/\varepsilon+1\), so \(\delta n\le(2\ln16+\varepsilon)/4<2\) and \(L\le8+(32n)^{1/2}\). Therefore \(-\ln(a2^{-(n+1)})=\ln(1/\delta)+L+(n+1)\ln2\le C_4/\varepsilon\le C_4/(c_1(\theta_c-\theta))\).
\end{proof}

\section{Haar integrals}\label{sec:haar}

Throughout this section \(\theta\in[\pi/4,\pi/2)\), \(\gamma=\tan\theta\), and \(\langle\cdot,\cdot\rangle\) is antilinear in its first argument. We use two standard facts (Lemma~\ref{lem:sphere}): the squared moduli of the coordinates of a uniform unit vector of \(\C^N\) are uniform on the simplex, and if \(U\) is Haar on \(U(4)\) and \((\hat\xi,\hat\xi')\) is a fixed orthonormal pair, then \(u_1=U\hat\xi\) is uniform on the unit sphere and, given \(u_1\), \(u_2=U\hat\xi'\) is uniform on the unit sphere of \(u_1^\perp\cong\C^3\). For \(y\in\C^2\setminus\{0\}\), \(y^\perp=(-\bar y_2,\bar y_1)/\|y\|\) satisfies \(\langle y^\perp,b\rangle=\det[y,b]/\|y\|\).

\begin{lemma}[Frame lemma]\label{lem:frame}
Let \(u_1,u_2\) be as above, let \(P:\C^4\to\C^2\) be a coordinate projection (\(PP^\dagger=\one\)), and put \(b_j=Pu_j\). Then \(\beta:=\|b_1\|^2\) has the Beta\((2,2)\) law, and conditionally on \(u_1\), \(\tau:=|\det[b_1,b_2]|^2/\|b_1\|^2\) has the Beta\((1,2)\) law. In particular \(\beta\) and \(\tau\) are independent, \(\E\tau=1/3\), and \(|\det[b_1,b_2]|^2=\beta\tau\).
\end{lemma}

\begin{proof}
\(\beta\) is the sum of two squared coordinates of \(u_1\), hence Beta\((2,2)\). Put \(e=P^\dagger b_1^\perp\in\C^4\). Then \(\|e\|=1\) and \(\langle e,u_1\rangle=\langle b_1^\perp,b_1\rangle=0\), so \(e\) is a unit vector of \(u_1^\perp\) that depends only on \(u_1\). Moreover \(\tau=|\langle b_1^\perp,b_2\rangle|^2=|\langle e,u_2\rangle|^2\), the squared modulus of one coordinate of a uniform unit vector of \(\C^3\), which is Beta\((1,2)\).
\end{proof}

\begin{lemma}[Nondegeneracy]\label{lem:nondegenerate}
For almost every \(g\), and every \(s\in S\), all \(n_{ab}\) are positive and \(d_{ab,cd}\ne0\) whenever \(ab\ne cd\).
\end{lemma}

\begin{proof}
Fix \(s\) and condition on \((u_1,u_2)\). The operator \(K_{\sigma_1}(u_1)\otimes K_{\sigma_2}(u_2)\) is invertible, since \(\det K_\sigma(u)=\sin\theta\cos\theta>0\). So it maps \(e_a\otimes e_b\) to a nonzero vector \(y\), and the coordinate plane spanned by \(e_a\otimes e_b,e_c\otimes e_d\) to a two-dimensional subspace \(V\); both are independent of \(U\). With \(P=\one\otimes\bra{\sigma_3}\), \(n_{ab}=\|y\|^2\|PU\hat y\|^2\) with \(\hat y=y/\|y\|\), which is positive almost surely by Lemma~\ref{lem:frame}. If \((\hat\xi,\hat\xi')\) is an orthonormal basis of \(V\), then \(d_{ab,cd}\) is a nonzero multiple of \(\det[PU\hat\xi,PU\hat\xi']\), whose squared modulus is \(\beta\tau>0\) almost surely by Lemma~\ref{lem:frame}.
\end{proof}

\begin{lemma}\label{lem:projection-average}
Let \(\xi,\eta\in\C^4\) with \(\xi\ne0\) be fixed, \(U\) Haar on \(U(4)\), and \(B=PU\) with \(P\) as in Lemma~\ref{lem:frame}. Then
\[
 \E\Bigl[\frac{|\det[B\xi,B\eta]|^2}{\|B\xi\|^2}\Bigr]=\frac13\Bigl(\|\eta\|^2-\frac{|\langle\xi,\eta\rangle|^2}{\|\xi\|^2}\Bigr).
\]
\end{lemma}

\begin{proof}
Write \(\hat\xi=\xi/\|\xi\|\) and \(\eta=\alpha_0\hat\xi+\alpha_1\hat\xi'\) with \(\hat\xi'\perp\hat\xi\) a unit vector. Then \(\det[B\xi,B\eta]=\|\xi\|\alpha_1\det[B\hat\xi,B\hat\xi']\) and \(\|B\xi\|^2=\|\xi\|^2\|B\hat\xi\|^2\), so the ratio is \(|\alpha_1|^2\tau\) with \(\tau\) as in Lemma~\ref{lem:frame} for \(u_1=U\hat\xi\), \(u_2=U\hat\xi'\). Finally \(|\alpha_1|^2=\|\eta\|^2-|\langle\hat\xi,\eta\rangle|^2\).
\end{proof}

\emph{One-qubit quantities.} For a Haar \(u\in U(2)\) and \(\sigma\in\{0,1\}\) put
\[
 g_\sigma=\bra{0}K_\sigma(u)^2\ket0,\qquad h_\sigma=\bra1K_\sigma(u)^2\ket1,\qquad c_\sigma=\bra0K_\sigma(u)^2\ket1 .
\]
Then \(g_\sigma h_\sigma-|c_\sigma|^2=\det K_\sigma(u)^2=\sin^2\theta\cos^2\theta\) and \(\sum_\sigma g_\sigma=\sum_\sigma h_\sigma=1\). Also \(g_0=\sin^2\theta\,t+\cos^2\theta\,(1-t)\) with \(t=|\bra0u\ket0|^2\), which is uniform on \([0,1]\); \(g_1\) has the same law. Hence \(\cos^2\theta\le g_\sigma\le\sin^2\theta\) and, for \(\theta>\pi/4\),
\begin{equation}\label{eq:inverse-g}
 \E\Bigl[\frac1{g_\sigma}\Bigr]=\int_0^1\frac{dt}{\cos^2\theta+(\sin^2\theta-\cos^2\theta)t}=\frac{2\ln\gamma}{\sin^2\theta-\cos^2\theta},
\end{equation}
with the value \(2\) at \(\theta=\pi/4\).

\begin{proof}[Proof of Theorem~\ref{thm:haar}(i)]
Fix \(s\), write \(K^{(i)}=K_{\sigma_i}(u_i)\) and \(P=\one\otimes\bra{\sigma_3}\), and let \(g^{(i)},h^{(i)},c^{(i)}\) be the one-qubit quantities of \(K^{(i)}\). Then \(v_{00}=PU\xi\) and \(v_{10}=PU\eta\) with \(\xi=K^{(1)}e_0\otimes K^{(2)}e_0\) and \(\eta=K^{(1)}e_1\otimes K^{(2)}e_0\), and \((\xi,\eta)\) is independent of \(U\). Here \(\|\xi\|^2=g^{(1)}g^{(2)}\), \(\|\eta\|^2=h^{(1)}g^{(2)}\) and \(\langle\xi,\eta\rangle=c^{(1)}g^{(2)}\), so by Lemma~\ref{lem:projection-average}
\[
 \E_U\Bigl[\frac{|d_{00,10}|^2}{n_{00}}\Bigr]=\frac13g^{(2)}\Bigl(h^{(1)}-\frac{|c^{(1)}|^2}{g^{(1)}}\Bigr)=\frac13\sin^2\theta\cos^2\theta\,\frac{g^{(2)}}{g^{(1)}}.
\]
Sum over \(\sigma_3\) (a factor \(2\)), over \(\sigma_2\) (using \(\sum_{\sigma_2}g^{(2)}=1\)) and over \(\sigma_1\), and use \eqref{eq:inverse-g} and the independence of \(u_1,u_2\):
\[
 \E\sum_s\frac{|d_{00,10}|^2}{n_{00}}=\frac23\sin^2\theta\cos^2\theta\cdot2\cdot\frac{2\ln\gamma}{\sin^2\theta-\cos^2\theta}=\frac83\,\frac{\ln\gamma}{\gamma^2-\gamma^{-2}},
\]
because \((\sin^2\theta-\cos^2\theta)/(\sin^2\theta\cos^2\theta)=\cos^{-2}\theta-\sin^{-2}\theta=\gamma^2-\gamma^{-2}\). With \(\gamma=e^{x/2}\), \(\gamma^2-\gamma^{-2}=2\sinh x\), so this equals \(\frac23x/\sinh x\). The statement for \(d_{00,01}\) follows from Lemma~\ref{lem:covariance}(ii). At \(\theta=\pi/4\) the same computation gives \(\frac23\cdot\frac14\cdot2\cdot2=\frac23\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:haar}(ii)]
Now take \(\eta=K^{(1)}e_1\otimes K^{(2)}e_1\), so \(\|\eta\|^2=h^{(1)}h^{(2)}\) and \(\langle\xi,\eta\rangle=c^{(1)}c^{(2)}\). Lemma~\ref{lem:projection-average} gives \(\E_U[|d_{00,11}|^2/n_{00}]=\frac13(h^{(1)}h^{(2)}-|c^{(1)}|^2|c^{(2)}|^2/(g^{(1)}g^{(2)}))\). Summing over \(s\) and using independence, \(a_3=\frac23(1-\kappa^2)\) with
\[
 \kappa=\sum_\sigma\E\Bigl[\frac{|c_\sigma|^2}{g_\sigma}\Bigr]=\sum_\sigma\E\Bigl[h_\sigma-\frac{\sin^2\theta\cos^2\theta}{g_\sigma}\Bigr]=1-2\sin^2\theta\cos^2\theta\,\E\Bigl[\frac1{g_0}\Bigr]=1-\frac34m,
\]
by \eqref{eq:inverse-g} and part (i). So \(a_3=\frac23(1-\kappa)(1+\kappa)=\frac23\cdot\frac{3m}4\cdot\bigl(2-\frac{3m}4\bigr)=m-\frac38m^2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:haar}(iii)]
Fix \(s\) and let \(M=M(g)\) be the \(2\times2\) matrix with columns \(v_{00},v_{10}\), that is, the operator \(y\mapsto M_s(g)(y\otimes e_0)\). Then \(n_{00}=\|Me_0\|^2\), \(d_{00,10}=\det M\), and \(n_{00}A_1^\lambda=|\det M|^{2\lambda}\|Me_0\|^{2-4\lambda}\). By Lemma~\ref{lem:covariance}(i) with \(w_2=\one\), \(M(g)w=M(g\cdot(w,\one))\) for every \(w\in U(2)\), so \(M\) and \(Mw\) have the same law. Averaging over a Haar \(w\) independent of \(g\) (Tonelli's theorem; \(\lambda\) real and the integrand positive),
\[
 \E[n_{00}A_1^\lambda]=\E\Bigl[|\det M|^{2\lambda}\int\|Mwe_0\|^{2-4\lambda}\,dw\Bigr].
\]
Let \(\mu_1\ge\mu_2>0\) be the squared singular values of \(M\); \(\mu_2>0\) almost surely by Lemma~\ref{lem:nondegenerate}. Since \(we_0\) is uniform on the unit sphere, \(\|Mwe_0\|^2=\mu_1t+\mu_2(1-t)\) with \(t\) uniform on \([0,1]\), and
\[
 |\det M|^{2\lambda}\int\|Mwe_0\|^{2-4\lambda}\,dw=(\mu_1\mu_2)^\lambda\int_0^1(\mu_1t+\mu_2(1-t))^{1-2\lambda}\,dt=:H_\lambda(\mu_1,\mu_2).
\]
For \(\mu_1\ne\mu_2\) and \(\lambda\ne1\),
\[
 H_\lambda(\mu_1,\mu_2)=\frac{\mu_1^{2-\lambda}\mu_2^\lambda-\mu_1^\lambda\mu_2^{2-\lambda}}{(2-2\lambda)(\mu_1-\mu_2)},
\]
which is invariant under \(\lambda\mapsto2-\lambda\), as numerator and denominator both change sign. For \(\mu_1=\mu_2\), \(H_\lambda=\mu_1\) for all \(\lambda\), and for \(\lambda=1\) there is nothing to prove. Hence \(\E[n_{00}A_1^\lambda]=\E H_\lambda(\mu_1,\mu_2)=\E H_{2-\lambda}(\mu_1,\mu_2)=\E[n_{00}A_1^{2-\lambda}]\) in \((0,\infty]\), for each \(s\). Next, \(\chi(0)=\E\sum_sn_{00}(s)=\bra{00}\sum_sM_s^\dagger M_s\ket{00}=1\), so \(\chi(2)=1\), and \(\chi(1)=m/2\) by part (i). By Hölder's inequality \(\ln\chi\) is convex, so \(\chi\le1\) on \([0,2]\). For complex \(\lambda\) with \(\operatorname{Re}\lambda\in[0,2]\), \(|n_{00}A_1^\lambda|=n_{00}A_1^{\operatorname{Re}\lambda}\) is integrable, Fubini's theorem applies, and the identity \(H_\lambda=H_{2-\lambda}\) holds verbatim, both sides being entire in \(\lambda\) for fixed \(\mu_1,\mu_2\).
\end{proof}

Our proof of (iii) follows the computation of \cite[App.~B, eqs.~(B6)--(B11)]{fsn}, where the function \(H_\lambda\) appears in (B10); the averaging over \(w\) and the use of Tonelli's and Fubini's theorems make it rigorous, including for complex \(\lambda\).

\begin{lemma}[Auxiliary bounds]\label{lem:aux}
\begin{enumerate}
\item[(i)] \(\E[1/n_{00}(s)]\le3/\cos^4\theta\) for each \(s\).
\item[(ii)] For \(t\in(0,1)\), \(\Lambda_t:=\E\sum_s|d_{00,10}(s)|^{-2t}=\E\sum_s|d_{00,01}(s)|^{-2t}<\infty\), and \(\Lambda_t\to8\) as \(t\downarrow0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) \(n_{00}=\|PU\xi\|^2=g^{(1)}g^{(2)}\|PU\hat\xi\|^2\ge\cos^4\theta\,\beta\) with \(\beta\) Beta\((2,2)\) by Lemma~\ref{lem:frame}, and \(\E[1/\beta]=\int_0^16(1-t)\,dt=3\).

(ii) Fix \(s\). With \(y=K^{(2)}e_0\) and \(\hat y=y/\|y\|\),
\[
 d_{00,10}=\det[PU(K^{(1)}e_0\otimes y),PU(K^{(1)}e_1\otimes y)]=\det K^{(1)}\cdot\|y\|^2\cdot\det[PU(e_0\otimes\hat y),PU(e_1\otimes\hat y)],
\]
and \((e_0\otimes\hat y,e_1\otimes\hat y)\) is an orthonormal pair independent of \(U\). By Lemma~\ref{lem:frame}, \(|d_{00,10}|^2=\sin^2\theta\cos^2\theta\,\|y\|^4\beta\tau\) with \(\beta\) Beta\((2,2)\) and \(\tau\) Beta\((1,2)\) independent, and \(\|y\|^2\ge\cos^2\theta\). So \(\E|d_{00,10}|^{-2t}\le(\sin\theta\cos^3\theta)^{-2t}\E[\beta^{-t}]\E[\tau^{-t}]<\infty\) for \(t<1\). By dominated convergence, with the dominating function \(1+|d_{00,10}|^{-2t_0}\) for some \(t_0\in(0,1)\), \(\E|d_{00,10}(s)|^{-2t}\to1\) as \(t\downarrow0\). Sum over the eight outcomes. The statement for \(d_{00,01}\) follows from Lemma~\ref{lem:covariance}(ii).
\end{proof}

\section{Partial results and open problems}\label{sec:open}

\subsection{Forced measurements}

In the forced-measurement version of the collapse process, all measurement outcomes are fixed in advance to \(\uparrow\) \cite[Sec.~III]{fsn}, that is, \(s=(0,0,0)\) at every node. The node tensors are then independent and identically distributed, and
\[
 \E_{\mathrm{forced}}[\varphi(Z')\mid z_1,z_2]=\E\,\varphi\bigl(\lmin(R)/\tr R\bigr),\qquad R=R_{(0,0,0)}.
\]
The Haar measure is invariant under \(u_i\mapsto u_i\sigma^x\) and \(U\mapsto(\one\otimes\sigma^x)U\), and \(K_\sigma(u\sigma^x)=K_{1-\sigma}(u)\); so the law of \(M_s(g)\) does not depend on \(s\). Equivalently, the forced process draws the outcomes uniformly and independently of the unitaries, whereas the Born rule correlates them with the unitaries. Without the Born weight, \(R\mapsto G(R/\tr R)\) is homogeneous of degree zero, the proof of Lemma~\ref{lem:born-concavity} does not apply, and we do not know whether the forced recursion is monotone for the increasing concave order. Feng, Skinner and Nahum find the forced transition at \(\langle A_1^{1/2}\rangle+\langle A_2^{1/2}\rangle=1\) \cite[eq.~(37)]{fsn}, that is, at \(2\chi_F=1\) with \(\chi_F\) below, and \(\theta_c^F\approx1.42010054727632\) \cite[eq.~(40)]{fsn}. One step towards the disentangling half is the following.

\begin{proposition}[Forced one-arm inequality]\label{prop:forced}
Let \(\psi(z)=(z(1-z))^{1/2}\), \(\gamma=\tan\theta\), and \(\chi_F=\E[A_1(s)^{1/2}]=\E[|d_{00,10}|/n_{00}]\) at \(s=(0,0,0)\). Then
\[
 \chi_F=\frac{128}{75}\,\frac{\ln\gamma}{\gamma-\gamma^{-1}},
\]
in agreement with \cite[eq.~(C31)]{fsn}, and for the forced node with inputs \((z,0)\),
\[
 \E[\psi(Z')]\le\chi_F\,\psi(z)\qquad\text{for all }z\in[0,1/2].
\]
\end{proposition}

\begin{proof}
For any \(2\times2\) density matrix, \(\psi(\lmin)=\det^{1/2}\). So by Lemma~\ref{lem:one-arm}, \(\psi(Z')=\psi(z)|d_{00,10}|/((1-z)n_{00}+zn_{10})\). By convexity of \(y\mapsto1/y\), \(1/((1-z)n_{00}+zn_{10})\le(1-z)/n_{00}+z/n_{10}\). Lemma~\ref{lem:covariance}(i) with \(w_1=\sigma^x\) and \(w_2=\one\) exchanges \(v_{00}\) and \(v_{10}\) and preserves the Haar measure at fixed \(s\), so \(\E[|d_{00,10}|/n_{10}]=\E[|d_{00,10}|/n_{00}]=\chi_F\). This proves the inequality. For the value, in the notation of Lemma~\ref{lem:projection-average} and its proof with \(\xi=K^{(1)}e_0\otimes K^{(2)}e_0\) and \(\eta=K^{(1)}e_1\otimes K^{(2)}e_0\), \(|d_{00,10}|/n_{00}=(|\alpha_1|/\|\xi\|)\,\tau^{1/2}\beta^{-1/2}\), where \(\tau\) is Beta\((1,2)\) and \(\beta=\|PU\hat\xi\|^2\) is Beta\((2,2)\), independent of each other and of \((u_1,u_2)\) by Lemma~\ref{lem:frame}. Now \(\E\tau^{1/2}=8/15\), \(\E\beta^{-1/2}=8/5\), and \(|\alpha_1|/\|\xi\|=\sin\theta\cos\theta/g^{(1)}\) has mean \(2\ln\gamma/(\gamma-\gamma^{-1})\) by \eqref{eq:inverse-g}.
\end{proof}

\begin{conjecture}[Forced two-input inequality]\label{conj:forced}
For the forced node and all \(z_1,z_2\in[0,1/2]\), \(\E[\psi(Z')\mid z_1,z_2]\le\chi_F(\psi(z_1)+\psi(z_2))\).
\end{conjecture}

Proposition~\ref{prop:forced} is the case \(z_2=0\). If Conjecture~\ref{conj:forced} holds, then \(\E\psi(Z_k)\le(2\chi_F)^k/2\) for the forced process, which gives the disentangling half of the forced transition at \(\theta>\theta_c^F\). The subadditivity of the square root does not suffice: the pointwise bound \((\det R)^{1/2}\le\sum_{\{i,j\}}(w_iw_j)^{1/2}|d_{i,j}|\) leaves a positive cross term of order \(\psi(z_1)\psi(z_2)\). The entangling half for forced measurements is also open. The forced node is monotone before normalisation, as \(R=v_{00}v_{00}^\dagger+\zeta_1v_{10}v_{10}^\dagger+\zeta_2v_{01}v_{01}^\dagger+\zeta_1\zeta_2v_{11}v_{11}^\dagger\) is increasing in \(\zeta_i=z_i/(1-z_i)\) in the Loewner order, but the normalisation breaks this, and the step \(\varphi(cy)\ge c\varphi(y)\) of Lemma~\ref{lem:one-step} has no analogue in the usual stochastic order.

\subsection{The typical value}

Theorem~\ref{thm:entangling}(ii) shows \(\E\ln Z_\infty>-\infty\) for \(\theta<\theta_c\), with no rate. Feng, Skinner and Nahum predict \(\ln Z_\infty^{\mathrm{typ}}\asymp-(\theta_c-\theta)^{-1/2}\) \cite[eq.~(67)]{fsn}. The sub-solutions constructed here have an atom at \(0\), so they give no lower bound on \(\E\ln Z_\infty\); a lower bound of this form would require control of the lower tail of \(Z_\infty\). At \(\theta=\theta_c\), \cite[eq.~(68)]{fsn} predicts \(\ln Z_k^{\mathrm{typ}}\sim-k^{1/3}\); Theorem~\ref{thm:disentangling}(b) gives only \(\E Z_k\le1/(2+3k/8)\).

\subsection{The essential singularity}

For Born-rule measurements Feng, Skinner and Nahum expect the mean to behave like the typical value, up to a more slowly varying prefactor \cite[Sec.~IV.D, after eq.~(74), and Fig.~11]{fsn}. For the mean, Corollary~\ref{cor:near} leaves two gaps.
\begin{enumerate}
\item[(1)] \emph{The logarithm in the lower bound.} It comes from Lemma~\ref{lem:window}, a pigeonhole bound polynomial in \(\Delta\), together with the cube in the Hölder step. A sharp small-deviation estimate for a random walk confined to a window, of the type of Mogul'skii \cite{mogulskii}, might allow a window of width \(\Delta\asymp\varepsilon^{-1/2}\) in the proof of Theorem~\ref{thm:refined}; this would give the lower bound \(\E Z_\infty\ge\exp(-C(\theta_c-\theta)^{-1/2})\). We have not carried this out.
\item[(2)] \emph{A matching upper bound.} An upper bound \(\E Z_\infty\le\exp(-c(\theta_c-\theta)^{-1/2})\) would require control of the nonlinear saturation of the recursion, which Theorem~\ref{thm:disentangling} only uses through the quadratic term. Feng, Skinner and Nahum note that their scaling forms resemble those of a branching random walk with a moving absorbing wall \cite[Sec.~I and Sec.~III.B]{fsn}, \cite{dsimon}. For a killed branching random walk, the near-critical survival probability was determined to leading exponential order by Gantert, Hu and Shi \cite{ghs}, and for the Derrida--Retaux recursive model \cite{dr} an essential singularity with exponent \(1/2\) was proved, under an integrability assumption, by Chen, Dagard, Derrida, Hu, Lifshits and Shi \cite{cddhls}. Their methods are candidates for a matching upper bound here.
\end{enumerate}

\appendix
\section{Standard facts}\label{app:standard}

\begin{lemma}[Increasing concave order]\label{lem:icv}
Let \(\nu,\nu'\) be laws on \([0,1/2]\). Then \(\nu\icv\nu'\) if and only if \(\int h\,d\nu\le\int h\,d\nu'\) for every continuous concave nondecreasing \(h:[0,1/2]\to\R\). In particular \(\nu\icv\nu'\) implies \(\int z\,\nu(dz)\le\int z\,\nu'(dz)\), and the relation \(\icv\) is transitive.
\end{lemma}

\begin{proof}
The functions \(\min(\cdot,t)\) are continuous, concave and nondecreasing, which gives one direction. Conversely, let \(h\) be continuous, concave and nondecreasing. Its right derivative \(h'\) is nonnegative and nonincreasing on \((0,1/2)\); let \(\kappa=\lim_{u\uparrow1/2}h'(u)\ge0\) and let \(\mu_h\) be the positive measure on \((0,1/2)\) with \(\mu_h((u,1/2))=h'(u)-\kappa\). Then, by Tonelli's theorem and \(z=\min(z,1/2)\),
\[
 h(z)-h(0)=\int_0^zh'(u)\,du=\kappa z+\int\min(z,t)\,\mu_h(dt),
\]
which also holds when \(h'(0+)=\infty\), since \(\int t\,\mu_h(dt)=h(1/2)-h(0)-\kappa/2<\infty\). Integrate against \(\nu\) and \(\nu'\).
\end{proof}

\begin{lemma}[Kolmogorov's maximal inequality]\label{lem:kolmogorov}
Let \(X_1,\dots,X_n\) be independent with mean zero and finite variance, and \(S_j=X_1+\dots+X_j\). Then \(\PP(\max_{j\le n}|S_j|\ge\Delta)\le\E[S_n^2]/\Delta^2\) for every \(\Delta>0\).
\end{lemma}

\begin{proof}
We include the standard proof. Let \(\tau\) be the first \(j\le n\) with \(|S_j|\ge\Delta\). For each \(k\le n\), the event \(\{\tau=k\}\) and \(S_k\) are functions of \(X_1,\dots,X_k\), so \(\E[S_k(S_n-S_k);\tau=k]=0\). Hence
\[
 \E[S_n^2]\ge\sum_{k\le n}\E[S_n^2;\tau=k]\ge\sum_{k\le n}\E\bigl[S_k^2+2S_k(S_n-S_k);\tau=k\bigr]=\sum_{k\le n}\E[S_k^2;\tau=k]\ge\Delta^2\PP(\tau\le n).\qedhere
\]
\end{proof}

\begin{lemma}[Uniform vectors and Haar frames]\label{lem:sphere}
\begin{enumerate}
\item[(a)] If \(y\) is uniform on the unit sphere of \(\C^N\), then \((|y_1|^2,\dots,|y_N|^2)\) is uniform on the simplex, and the sum of \(j\) of these coordinates has the Beta\((j,N-j)\) law. In particular \(|y_1|^2\) is uniform on \([0,1]\) for \(N=2\) and Beta\((1,2)\), with density \(2(1-t)\), for \(N=3\); and \(|y_1|^2+|y_2|^2\) is Beta\((2,2)\), with density \(6t(1-t)\), for \(N=4\).
\item[(b)] If \(U\) is Haar on \(U(N)\) and \((\hat\xi,\hat\xi')\) is a fixed orthonormal pair, then \(U\hat\xi\) is uniform on the unit sphere and, conditionally on \(U\hat\xi\), the vector \(U\hat\xi'\) is uniform on the unit sphere of \((U\hat\xi)^\perp\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A uniform unit vector is \(G/\|G\|\) for a standard complex Gaussian vector \(G\), whose squared moduli \(|G_i|^2\) are independent standard exponential variables; normalised independent exponentials are uniform on the simplex, and partial sums of the Dirichlet\((1,\dots,1)\) law are Beta distributed. (b) The joint law of \((U\hat\xi,U\hat\xi')\) is invariant under \((u_1,u_2)\mapsto(Vu_1,Vu_2)\) for every \(V\in U(N)\), by left invariance of the Haar measure. The first marginal is therefore the uniform law on the sphere. Applying the invariance with \(V\) in the stabiliser of \(u_1\) shows that the conditional law of \(u_2\) given \(u_1\) is invariant under that stabiliser, which acts transitively on the unit sphere of \(u_1^\perp\).
\end{proof}

\clearpage
{\raggedright
}
\end{document}